\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Lusztig's conjectures and cells in two-dimensional Coxeter groups},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{Lusztig's conjectures and cells in two-dimensional Coxeter groups}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
The Kazhdan--Lusztig cells of a Coxeter system depend on a weight attached to each conjugacy class of simple reflections.
We call a finite-rank system two-dimensional if every finite standard parabolic subgroup has rank at most two.
In dimension two, we prove P1--P15 for positive integral weights and determine the \(a\)-function and one-sided cells for nonnegative ordered weights.
We establish two-sided chamber generation and characterize one-sided generation.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The canonical basis of Kazhdan and Lusztig \cite{KL} defines
left, right and two-sided cells through multiplication in the
Hecke algebra. For unequal parameters, Lusztig
\cite[\S\S13--15]{LusztigBook} formulated fifteen properties
relating these cells to the degrees and leading coefficients of
the multiplication laws. His function $\ba_L(w)$ measures the
largest degree of a structure constant with output $w$ at
weight $L$. Chen and Hu \cite[Theorems~1.3--1.5]{CHbound}
proved boundedness in finite rank. Determining which outputs
attain a specified degree requires more information about
reduced expressions.

For Coxeter groups with complete graph, Xi \cite{XiComplete}
studied the $\ba$-function and the lowest two-sided cell.
Xie \cite[Theorems~6.11, 6.13, 6.14 and~8.2]{XieComplete}
described the cells and the factorization of the canonical
basis on each level. His decreasing induction also applies
to right-angled groups \cite[\S9 and Appendix~B]{XieComplete}.
Gao and Xie \cite[Theorems~9.1--9.2]{GaoXie} established
the rank-three results needed here. In affine types
$\widetilde C_2$ and $\widetilde G_2$, Guilhot
\cite[Theorems~5.1--5.4]{Guilhot} determined the partitions,
and Guilhot and Parkinson \cite{GPC,GPG} proved P1--P15.
Guilhot \cite[Conjecture~3.3 and Remark~5.6]{Guilhot}
asked more generally whether one can recover cells in an
infinite Coxeter group by taking connected components of
levels computed from finite parabolic factors.

For hyperbolic polygon groups, Belolipetsky, Gunnells and
Scott \cite[Conjecture~3.1]{BGS} proposed a two-sided cell
partition and a value on each part at equal parameters.
Earlier cases include right-angled polygons
\cite[Corollary~5.7]{Belo}, polygons with equal angles
under the crystallographic condition \cite[Remark~5.5]{BGS}
and hyperbolic triangles \cite[Corollary~9.7]{GaoXie}.
A comparison of two longest elements will give both the
partition and the order for irreducible two-dimensional systems.

We address this question for a finite-rank Coxeter system
$(W,S)$ in which every finite standard parabolic subgroup
has rank at most two. We call such a system
\emph{two-dimensional}. We impose no bound on the number of commuting pairs
or on the finite rank of the system. The diagonal
degree test and the parabolic reduction of \cite{SeriesV}
allow us to work in subsystems in which every pair has
finite exponent. For free products at positive integral
weights, Tang's research notes
\cite[round~16, \texttt{free\_product\_closure.md}, \S\S1, 5]{TangNotes}
give a maximum over the factors and a rule for leading
multiplication. The notes also treat amalgamation under
finiteness assumptions on the common parabolic or the
distinguished sets of the factors
\cite[round~17, \S\S7 and~10 of the finite-overlap note]{TangNotes}.
To identify the one-sided cells we use the polygons and
walls of the Davis complex \cite[\S2]{MOP2D}.
The comparison of paths through a polygon gives a shortest
element in every component and determines how its
attaining factor can be extended.

Bonnaf\'e \cite[\S\S3--4]{BonSemi} asked how cells and
their integral modules vary with the parameters. Geck's
parabolic induction and restriction results
\cite{GeckInd,GeckRelative} and the decomposition of
Bonnaf\'e and Dyer \cite{BonDyer} provide the relevant
maps at a wall. Earlier cases include the type $B$ arrangement
\cite[Theorem~4.9]{ZS}, finite integral transfer
\cite[Theorem~4.2 and Corollary~4.4]{ZFinite} and the
rank-two affine filtrations \cite[Theorem~6.4]{ZAffine}.
The degree detection, specialization and module theorems of
\cite{SeriesII,SeriesIII,SeriesIV} give refinement and
filtrations once their integral hypotheses hold. The reverse
inclusion for cells asks whether every wall equivalence can
be realized by chamber equivalences and translations by
zero-weight generators. In dimension two the answer depends
on the side and, for one-sided cells, on which generators
have weight strictly below a specified value.

Write $m_{st}$ for the order of $st$ and $\bar s$ for the
conjugacy class of $s$ in $S$. A weight $X$ is constant on
these classes and takes values in a totally ordered abelian
group. A factor of $w$ is a consecutive subword of a reduced
expression, and a prefix is a factor starting at the first
letter. Write $W_K$ for the subgroup generated by $K\subseteq S$
and $\ba_{X|_K}$ for its intrinsic function. Compare the linear forms
in Section~\ref{sub:markers}, including both orientations
of each finite even pair of exponent at least four. Add
the sign images and the coordinate hyperplanes.
Chambers are its open regions.
An incident chamber has $X$ in its closure, interpreted by
signs at an ordered weight. Generation on a given side means
that the wall partition is the equivalence relation generated
by the incident chamber cells and by translations on that
side by the zero-weight generators.

\begin{theorem}[Cells from spherical factors]\label{th:mainVI}
Let $(W,S)$ be two-dimensional.
\begin{enumerate}
\item Lusztig's properties {\rm P1--P15} hold at every
positive integral weight. At every nonnegative ordered weight
$X$ one has
\[
 \ba_X(w)=\max\{\ba_{X|_K}(d): W_K\text{ finite},\
                   d\in W_K,\ d\text{ a factor of }w\}.
\]
Right cells are the connected components of the graph of
steps $w\leftrightarrow ws$ preserving this maximum, with
$s\in S$. Each has a unique shortest element, a prefix of
every member. Inversion gives the left cells.
For irreducible $W$ at $X(s)=1$ for all $s$, the two-sided
preorder defined by multiplication on both sides satisfies
$x\leq_{LR}y$ exactly when $\ba_X(x)\ge\ba_X(y)$.
This gives both assertions of \cite[Conjecture~3.1]{BGS}
for hyperbolic polygon groups.
\item The cell partitions are constant on facets. Under
incidence they refine the boundary partitions and give
finite filtrations of the integral cell modules.
Two-sided generation holds at every weight.
\item Use the conjugacy classes of $S$ as independent
parameters and take $X\ge0$ by changing signs. Consider every
choice of $i,s,p,q\in S$ satisfying
\[
 X(i)=0<X(s)=a,\qquad \bar p=\bar q=\bar s,\qquad
 p\ne q,\qquad m_{si}=2m_{pq}<\infty .
\]
Both one-sided generation assertions hold at $X$ if and only
if for each such choice there is a $t$ with
\[
 \{p,q\}=\{s,t\},\qquad
 (m_{st},m_{si},m_{ti})=(3,6,2),\qquad
 \{u\in S:X(u)<3a\}=\{s,t,i\}.
\]
In particular Bonnaf\'e's conjectures A and B hold on the
strictly positive domain.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} fixes the conventions and records the
parabolic and degree results used in the proofs.
Section~\ref{sec:pos} proves the shortest-prefix and
concatenation results for the factor maximum.
Section~\ref{sec:twod} proves the degree formula and describes
the basis and leading ring on each level. It also compares
two spherical longest elements and determines the
equal-parameter order.
Section~\ref{sec:cut} verifies Xie's three degree and length
conditions when no commuting pair has a common finite
neighbour. Section~\ref{sec:complete} treats the coordinate
faces of these systems. Section~\ref{sec:twodfaces} proves the
general generation criterion and Section~\ref{sec:triangle}
applies it to hyperbolic triangles.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}
\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subseteq S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A set $K$ is
\emph{2-spherical} when $m_{st}<\infty$ for any distinct
$s,t\in K$. Write $\operatorname{supp}(w)$ for the set of
letters of a reduced expression of $w$, which is independent
of the expression by the word property. For distinct $s,t$
put $[s,t]_j=sts\cdots$ with $j$ letters, starting with $s$.
A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For the wall comparisons we use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

For a system of reductions
in which each step decreases a nonnegative integer,
Newman's lemma \cite{Newman} gives a unique final
result if every two immediate reductions of one object
admit a common further reduction, allowing zero steps.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. For example, if $Y(s)>0=X(s)$, then
$\spc(C_s^Y)=T_s+1=C_s^X+C_1^X$. Thus the lower terms
of~\eqref{eq:trans} can already occur in rank one.
See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero. In
\cite[Theorem~B.1 and (B.2)]{CHbound} the proof assigns
to a path of the standard product $T_xT_y$ ending at
$z$ a set of positive roots made negative by both $y$
and $z$. In our convention this set is contained in
$\operatorname{Inv}(y^{-1})\cap\operatorname{Inv}(z^{-1})$.
Distinct roots in it have pairings of absolute value
less than one.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
For completeness, P3 requires, for every $y$, a unique
distinguished $d$ with $\gamma_{y^{-1},y,d}\ne0$.
In that case P5 gives $\gamma_{y^{-1},y,d}=n_d=\pm1$.
Property P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.

In particular, at a positive integral weight (H1)--(H4)
and P12 imply P1--P15. Indeed (H3) gives P3, P5, P6 and P13,
and the coefficient of a distinguished basis element in a
product is given by its signed selector and the trace pairing,
which gives P2. Cyclicity follows by writing a leading
coefficient as the trace of a triple product, and (H2) gives
P8. The equal-value comparisons give P9--P11. Finally
$t_x^*t_x$ is nonzero by~\eqref{eq:weakorth}, so (H2)
places $x$ and $x^{-1}$ in one two-sided cell, proving P14.
For (H4) we use precisely the formulation of P15 above.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and $\widetilde W=\langle\widetilde S\rangle$. We call
$\widetilde W$ the \emph{positive kernel}, as it is the
kernel of the retraction onto $G$ killing every letter outside
$I$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
For $w=xg$ with $x\in\widetilde W$ and $g\in G$, write
$\pi(w)=x$. The number
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), then $\ba(xg)=\widetilde{\ba}(x)$ by
\eqref{eq:zero}, and the trace vanishes off the identity
group component. Comparisons are comparisons in the positive
system up to the action of $G$. Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J\otimes 1_G$, the identity
component of this crossed product. The idempotent of the left cell $G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. For the lift of right
cell relations, use the same triangular comparison
as in~\eqref{eq:induce} before taking the cell quotient.
Filter $\HH_L$ as a right $\HH_K$-module by the length
of the shortest representative $p\in W^K$. In the graded
piece at $\ell(p)$ the image of $C_{pk}$ is $T_p C_k$
for $k\in W_K$. Indeed the terms of $\overline{T_p}-T_p$
lie in shorter cosets, so bar invariance and triangularity
give this identity. Hence a right arrow $k\longrightarrow k'$
in $W_K$ lifts to $pk\longrightarrow pk'$ with the same
coefficient. Compare \cite[proof of Theorem~3.6]{SeriesV}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Positive factor formulas}\label{sub:markers}
We specify the cell descriptions used in the examples and
applications. A complete Coxeter graph here means
$m_{st}\ge3$ for all distinct $s,t$, allowing $\infty$.
A right-angled system has off-diagonal exponents $2,\infty$.
For a positive ordered weight call each spherical longest
element $w_K$ \emph{active}, with $F_L(w_K)=L(w_K)$.
This includes $1$ and the simple letters. If $m_{st}=2k\ge4$
is finite and $L(s)>L(t)$, also declare the alternating
word $d=tw_{\{s,t\}}$ of length $2k-1$ active, with
\[
        F_L(d)=L(s)+(k-1)(L(s)-L(t)).
\]
It begins and ends with $s$. In a right-angled system the
active elements are exactly the longest elements on
sets of mutually commuting letters, called cliques.
In a complete graph or an irreducible
infinite nonaffine system of rank three, finite standard
parabolics have rank at most two.

\begin{proposition}[Xie and Gao--Xie]\label{prop:factor}
For a complete graph, a right-angled system or an irreducible
infinite nonaffine system of rank three, the integral hypothesis
holds at positive weights. At positive integral weights one has
\begin{equation}\label{eq:factors}
 \ba_L(w)=\max\{F_L(d):d\text{ active and a factor of }w\}.
\end{equation}
Each right cell has a unique shortest member $h$, a prefix of
every member. All its proper prefixes have strictly smaller
value, and $h$ ends in an active $d$ attaining its value.
Right cells are the connected components of the graph of
right simple steps at constant value. For complete graphs
each level is a single two-sided cell.
\end{proposition}
For complete graphs use
\cite[Theorems~6.13, 7.3 and~8.2]{XieComplete}.
For right-angled systems apply
\cite[Theorems~9.5--9.6 and B.1]{XieComplete},
using Theorem~B.1 on every standard parabolic.
In rank three \cite[Theorem~9.1]{GaoXie} gives P1--P15.
We use the cell formula of
\cite[\S3 and Theorem~9.2(1)--(3)]{GaoXie} only for
$S=\{r,s,t\}$ with $m_{rt}=2$ and
$1/m_{rs}+1/m_{st}<1/2$, where $1/\infty=0$.
For the shortest prefixes and the extension to positive
ordered weights see \cite[Proposition~2.2 and the
paragraph following Example~3.3]{SeriesII}.

In dimension two we use the following \emph{factor comparison
arrangement}. Compare, in pairs, the distinct linear forms
\[
 0,\qquad L(s),\qquad L(w_{\{s,t\}}),\qquad
 kL(s)-(k-1)L(t).
\]
Here the third form occurs for every finite pair and the last
for both orders of every pair with $m_{st}=2k\ge4$.
Take the hyperplanes of equality, their images under sign
changes and the coordinate hyperplanes. If only the positive
domain is in use we may omit the sign images and coordinates.
For a word, retain only forms supplied by actual factors, so
the last form requires the factor $[s,t]_{2k-1}$. At
nonnegative weights the orientation with $L(s)\le L(t)$ is
dominated by a singleton in that word. Thus both orientations
may be kept in a maximum even when activity changes.

For example, in $I_2(4)$ with $L(s)=3$ and $L(t)=1$, the singleton $s$
has value $3$, the alternating word $sts$ has value $2\cdot3-1=5$,
and the longest word $stst$ has value $2(3+1)=8$. Thus the spherical longest elements alone would miss
the intermediate value. In this example \eqref{eq:covercoef}
also gives $[C_s](C_{st}C_s)=v^2+v^{-2}$.
Consequently $st\sim_R s$, whereas the longer word $sts$
has strictly larger value.

For the application to \cite[\S3, Conjecture~3.1 and
Example~3.2]{BGS}, take the reflections in the sides of a
hyperbolic Coxeter polygon. Sides meeting at angle $\pi/e$
give exponent $e$. All other pairs, including those meeting
at an ideal vertex, have infinite exponent. List the distinct
finite exponents as $e_1<\cdots<e_q$. At unit weights put
$C_{\rm id}=\{1\}$ and let $C_0$ consist of the nonidentity
elements with a unique reduced expression. For $1\le i\le q$
let $C_i$ consist of elements with a dihedral longest factor
of length $e_i$ and none of greater length. The conjecture
asserts that these sets are the two-sided cells and that
$\ba$ takes the value $e_i$ on $C_i$ for $i\ge1$.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis. For the spherical
groups needed in dimension two the dihedral calculation in
\cite[\S4]{XieComplete} also suffices.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

For $\widetilde C_2$ and $\widetilde G_2$ we use the proofs
of P1--P15 in \cite{GPC,GPG} and the partitions and their variation in
\cite[Theorems~5.1--5.4]{Guilhot}. For equal positive
weights we use \cite[\S15]{LusztigBook} with \cite{EW,CHbound}.
The transition to ordered weights for the two unequal affine
systems of root rank two is also given in \cite[Lemma~6.2 and Theorem~6.4]{ZAffine}.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. With P12 and (H1)
it gives $\ba_L=m_L$. Indeed, an attaining factor $d$
has $m_L(d)=m_L(w)$ by inclusion of factors, and deleting
the parts around it stays in this fibre. Thus $w$ and $d$
are in one two-sided cell and P12 computes its value.
In particular the formula~\eqref{eq:factors} applies
to these two affine groups, by the dihedral calculation
\cite[Table~1]{Guilhot}. The value formula extends to
ordered positive weights by the argument of
\cite[Theorem~3.1 and the argument following Example~3.3]{SeriesII}
using Lemma~\ref{lem:sign}.
For every ordered weight on a finite standard parabolic,
intrinsic values are computed there. In particular, in a
two-dimensional system the expression in~\eqref{eq:Gmax} at
a positive weight is the maximum of the active factor forms,
regardless of whether the ambient value formula is known.

In finite type (H1)--(H4) hold also with zero parameters
by Section~\ref{sub:zero}, and pass to ordered weights
by \cite[Theorem~3.1]{SeriesII}. In a direct product
the bases and cell modules are tensor products, the
orders are componentwise and the values add.

\subsection{A criterion for systems of dimension two}\label{sub:crit}
We use Xie's criterion both in Section~\ref{sec:cut}
and on the positive kernel in Section~\ref{sec:complete}. Suppose all finite standard
parabolics have rank at most two and the weight is positive
integral. Write $f(w)$ for the right side of~\eqref{eq:factors},
whether or not the formula has been proved. Put
$\Omega_N=\{w:f(w)=N\}$ and $W_N=\{w:\ba(w)=N\}$, with
similar conventions for inequalities. Let $D_N$ be the
active elements of value $F_L(d)=N$. For $d\in D_N$ put
\[
 U_d=\{y:d\cdot y\in\Omega_N\},\qquad
 B_d=\{x\in U_d^{-1}: f(u)<N\text{ for every proper prefix }
                                      u\text{ of }xd\}.
\]
The dot in this definition requires length additivity.
The definitions of $\Omega_N,D_N,U_d,B_d$ make sense for any
positive ordered weight and any level $N$ in its value group.

For the integral induction assume at a given $N$ that
$W_{>N}=\Omega_{>N}$ is a two-sided lower set, the values
agree with $f$ there and P1, P4 and P8 hold above $N$.
Thus the trace bound and the monotonicity hold there, and a
leading coefficient at such an output has the cell support
of (H2). Use $\mathsf T_w$ for the image of
$T_w$ in the quotient by its canonical span, and take
degrees of vectors in the surviving standard basis.
The following are
\cite[Lemmas~3.2--3.4, 3.9]{XieComplete}. The images of
the $T_w$ with $w\in W_{\le N}$ form a basis. The other
standard images have strictly negative degree. Every
$\mathsf T_x\mathsf T_y$ has degree at most $N$, strictly
less if an input is removed. For a finite standard parabolic
this quotient agrees on its image with the analogous
finite quotient, since the factor description of $f$ there
is the intrinsic finite formula. We use the following three
conditions of \cite[Conjecture~9.3]{XieComplete}, equivalently
\cite[Conjecture~3.1]{GaoXie}.
\begin{enumerate}
\item[(i)] Equality $\deg(\mathsf T_x\mathsf T_y)=N$
requires $x,y\in\Omega_N$.
\item[(ii)] For $b\in B_d$ and $y\in U_d$ one has
$bdy=b\cdot d\cdot y$.
\item[(iii)] For $x\in U_d^{-1}$, $y\in U_d$, $u\le d$,
\[
       \deg(\mathsf T_{xu}\mathsf T_y)\le-\deg p_{u,d},
\]
strictly if $x\in B_d$ and $u<d$. Here $p_{d,d}=1$.
\end{enumerate}
Under these conditions and the higher-level hypotheses,
\cite[Theorems~9.4--9.6]{XieComplete} gives $W_N=\Omega_N$
and the right cells $bdU_d$ on this level, and the induction
proves P1--P15 when performed also in the standard
parabolics. See \cite[Theorem~3.2]{GaoXie}. The downward
induction may start at any common degree bound for this
group and its standard parabolics. Indeed one can start
above both that bound and $\max_d F_L(d)$ and apply the
degree estimate down to $N=\max_d F_L(d)+1$.
At each of these steps $\Omega_N$ is empty, so (i) rules
out degree $N$ in all standard products. The quotient here
is the whole algebra by downward induction. The two triangular
changes of basis then rule out degree $N$ in all canonical
products. This gives the sharp initial bound in
\cite[Theorem~9.6]{XieComplete}.
The initial bound is available by \cite{CHbound}.

For clarity we list the finite degree estimates used with
this criterion, from \cite[Lemmas~4.2, 4.11 and
Proposition~4.12]{XieComplete}. For $K=\{s,t\}$ with
$3\le m_{st}<\infty$ and surviving $u,v\in W_K$, write $c_z$ locally for the coefficient of $\mathsf T_z$ in
$\mathsf T_u\mathsf T_v$ in the finite quotient. Its degree
is at most $N$, with equality only if $f(u)=f(v)=N$.
One has $\deg c_1\le0$, and for $r\in K$ one has
$\deg c_r\le L(r)$, with equality only if $ru<u$ and
$vr<v$. If $\deg c_{st}>0$, the possibilities are
$L(s)$ with $su<u$ or $L(t)$ with $vt<v$, with two
additional alternatives for $u=v$. These are $L(s)+L(t)$
at $w_K$ and $|L(s)-L(t)|$ at the active alternating
word of length $m_{st}-1$.
For $d=w_K$ one has $-\deg p_{u,d}=L(d)-L(u)$.
For the active word of length $m_{st}-1$ one has
$-\deg p_{u,d}=F_L(d)-L'(u)$, where $L'$ changes the sign
of the lighter weight. The first formula holds also for
$m_{st}=2$ and singletons.

\subsection{Wall geometry in dimension two}\label{sub:davpolygon}

Assume every finite standard parabolic has rank at
most two. For Section~\ref{sub:geomdiamond} use the
polygonal realization of the Davis complex \cite[\S2, pp.~3--4]{MOP2D}. The vertices are
the elements of $W$, the edges are the Cayley edges, and each
coset of a finite standard dihedral subgroup of exponent $n$
bounds a regular Euclidean $2n$-gon. The complex is
$\mathrm{CAT}(0)$. Its reflection walls are convex and
separating. A reduced edge path, equivalently a minimal gallery of chambers,
crosses each wall at most once. Thus a minimal gallery to $y$ from
$1$ crosses precisely the walls separating $1$ from $y$.
A vertex $v$ is a prefix of $y$ if and only if its set of
separating walls is contained in that of $y$, by counting
the walls between $v$ and $y$.

A wall runs along diameters joining midpoints of opposite
edges. It is a tree, possibly a point, by convexity and
unique geodesics. Distinct walls can only meet at a polygon
centre, and then meet just once. Through a centre there are
$n$ walls at intervals $\pi/n$ modulo $\pi$. For a weight $X$ the weight of
a wall is $X(u)$ for any edge of label $u$ dual to it, since
all these labels are conjugate. For the comparison inequalities and projections in
$\mathrm{CAT}(0)$ spaces see
\cite[Chs.~II.1--II.2]{BridsonHaefliger}.
We use geodesic triangles with corners at centres. Their angles have sum at most
$\pi$ by Euclidean comparison in the complex. Likewise the
sum for a quadrilateral is at most $2\pi$ by drawing a
diagonal. Angles at the corners are measured in the open polygons.
In all angle estimates we first use an integral realization
of the finitely many factor comparisons and coordinate signs
by Lemma~\ref{lem:sign}. It preserves the galleries, the
attaining factors and their marked walls. In a positive
kernel of infinite rank this argument takes place in the
finite-rank standard parabolic on the letters of the
galleries under consideration. The word property preserves
all factor maxima in that parabolic.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

For finite rank, the integral hypothesis on the relevant
zero sets gives refinement under specialization
\cite[Theorem~4.3]{SeriesIII}. Under the hypothesis on
all zero sets the parabolic Schur element
comparisons give an arrangement for A(a)
\cite[Corollary~5.7]{SeriesIII}. On a relatively open rational cone with fixed coordinate
signs, linearity of every value implies constancy of all
three partitions under the integral hypothesis on the
corresponding zero set \cite[Theorem~6.1]{SeriesIII}.
We apply this separately to every facet. Equivalently, for
an arrangement obtained from a finite list of value forms,
one may apply \cite[Corollary~5.6]{SeriesIII} once P1 and P4
hold on a dense set of strictly positive integral directions
and (H4) holds at all nonnegative integral weights.
For any incidence with constant partitions on the
facets, under the corresponding integral hypotheses,
the integral filtrations are those of
\cite[Theorem~6.3]{SeriesIV}. More precisely, if the facet of $X$ is incident to
the facet of $Y$ and $E$ is an $X$-cell, the sections
after augmentation are
\[
 \bigoplus_{\substack{D\subseteq E,\ D\text{ a }Y\text{-cell}\\
                       \ba_Y(D)=b}}\widehat V_D^Y
\]
on the chosen side, taken in decreasing order of $b$.
Only finitely many sections are nonzero. This holds
independently of generation. In particular A implies B
under these hypotheses \cite[Corollary~6.4]{SeriesIV}.

We collect the precise results of \cite{SeriesV} that will be
used in the proof. For a level $E$ with (T), let
$\mathcal Q_E$ be the quotient of the Hecke-algebra span of
the canonical indices of value at least $E$ by the span at
strictly greater values. Its canonical basis is denoted by
$c_w$, $\ba_X(w)=E$. We view a constant coefficient in this
basis as an element of $J[E]$ by replacing $c_w$ by $t_w$.
For spherical $F$ we always compute the distinguished
indices in $W_F$ with the restricted weight.

\begin{enumerate}
\item Under (T), if every element has a spherical factor of
the same value and the spherical rank is at most two, then
(H1)--(H4) hold, including at zero coordinates
\cite[Corollary~3.7]{SeriesV}. For positive weights and a
right cell $D$ of value $E$, consider all triples
\[
 F\text{ spherical},\quad p\in W^F,\quad
 d\in W_F\text{ distinguished},\quad
 \ba_X(d)=E,\quad pd\in D.
\]
The proof of \cite[Theorem~3.6, in particular (3.8)]{SeriesV}
gives such a triple and, at a minimum of $2\ell(p)+\ell(d)$,
gives $u^*u=n_dt_d$ for $u=t_{pd}$, with $u u^*$ acting by
left multiplication as projection onto the span of $D$.
If $d$ is the only element of value $E$ in $W_F$,
\cite[Lemma~3.2, (3.3)]{SeriesV} gives, for
$p,y^{-1}\in W^F$ with $\ba_X(pd)=\ba_X(dy)=E$,
\[
  \deg(T_p c_d T_y)\le0,\qquad
  [v^0](T_p c_d T_y)=n_d t_{pd}t_{dy}.
\]
The degree estimate does not require length addition in
$pdy$.
\item At a positive integral weight, P1--P15 are equivalent
to their validity in all maximal $2$-spherical standard
parabolics. Under these hypotheses the value of $w$ is the
maximum of the intrinsic values of its factors in those
parabolics \cite[Theorem~4.8, (4.13)]{SeriesV}.
\item Take $f=m_L$ and the higher-level hypotheses of
Section~\ref{sub:crit}. The diagonal test
\[
       f(x)<N\quad\Longrightarrow\quad
       \deg(\mathsf T_{x^{-1}}\mathsf T_x)<N
\]
propagates the induction to level $N-1$. Its validity at
all levels gives $\ba_L=m_L$, (T) and P15, and the value
formula conversely implies the test
\cite[Theorem~3.29]{SeriesV}.
For a shortest violation $x=U\cdot y$ take its parabolic
prefix $U$ on $D$ with $\operatorname{supp}(U)=D$.
If $W_D$ satisfies P4, P8 and the factor formula, then for
some $z\in W_D$ of support $D$ the product $y^{-1} z y$
fails to be length-additive \cite[Lemma~3.31]{SeriesV}.
In dimension two this is impossible when $D$ contains a
commuting pair \cite[Lemma~5.2]{SeriesV}.
Still in dimension two, if $S$ is $2$-spherical of
cardinality at least four, $S$ contains a commuting pair
and $D$ omits just one generator
and contains no commuting pair, the same violation is
excluded by \cite[Lemmas~5.3 and~5.6]{SeriesV}.
\item If the degree at each output is bounded by the factor
maximum on a dense set of strictly positive integral
directions, each element has a spherical factor of its
value at every nonnegative ordered weight
\cite[Corollary~3.30]{SeriesV}. In applying this assertion
we obtain (T) and parabolic equality separately from
\cite[Theorem~4.7]{SeriesII}. To pass from all finite-rank
parabolics of a positive kernel to their union we use
\cite[Proposition~3.4]{SeriesII}. It applies at a fixed
restricted weight and passes (H1)--(H4) and attainment of
the degree maxima to the union.
\end{enumerate}

\section{Positive weights and descent sets}\label{sec:pos}

\subsection{A shortest-prefix argument}\label{sub:short}

Use the arrangement comparing the forms in
Section~\ref{sub:markers}, with both orientations of each
even pair. In this section weights are strictly positive.
We first give a proof of generation in which the choice of
incident chamber may depend on the word.

\begin{theorem}\label{th:positive}
The positive-domain assertions of Conjectures~A and B hold
for complete graphs of arbitrary finite rank and for all
irreducible infinite nonaffine systems of rank three.
For Conjecture~B one may take any finite arrangement with
constant cell partitions on its positive facets.
\end{theorem}
\begin{proof}
Constancy and refinement follow from
Proposition~\ref{prop:factor} and \cite[Theorem~4.3]{SeriesIII},
using $(X,Y)\to X$ for incident weights. Let $\approx$
be the join of the right partitions of the chambers incident
to $X$. For each $w$, denote the shortest prefix in its
right $X$-cell by $h(w)$. We prove $w\approx h(w)$ by
induction on length. Assume $h(w)\ne w$. All proper
prefixes of $w$ having value $\ba_X(w)$ are already
$\approx$-equivalent to $h(w)$ by induction. It suffices
to find an incident chamber in which some such prefix
still has the value of $w$.

Suppose this fails. By refinement $w$ must be the shortest
element of its right cell in \emph{every} incident chamber.
It therefore ends in an attaining active factor $d$ there.
It lies in the left cell of $d$, by the suffix comparison
and (H1). Consequently
\begin{equation}\label{eq:Rsuffix}
                      \mathcal R(w)=\mathcal R(d).
\end{equation}
Fix an attaining active factor in $h(w)$ at $X$ and denote
its form by $F$. We may use $F$ as a lower bound on the
value of this proper prefix after perturbation.
Use weights $(X,\eta,\eta')$, where $\eta$ is a real
direction on the classes and $\eta'$ breaks any remaining
ties generically. Only forms tied at $X$ can attain the
value in this lift.

If $\mathcal R(w)=K$ has two elements, the only possibility
in~\eqref{eq:Rsuffix} is $d=w_K$. Choose $\eta$ making
$F(\eta)>\eta(w_K)$ if the two forms differ. If identical,
any direction works. Thus $h(w)$ has value at least that
of $w$ in this chamber, a contradiction.

Otherwise $\mathcal R(w)=\{s\}$. Write $S_0$ for the
coordinate form of $s$. All possible attaining suffix
forms in~\eqref{eq:Rsuffix} belong to the list
\begin{equation}\label{eq:candidates}
             S_0,\qquad k S_0-(k-1)T
\end{equation}
with $k\ge2$ and $T$ a different coordinate form.
Each has value one on the all-ones direction.
We make $F$ dominate all candidates tied at $X$,
allowing equality only between identical forms. In
particular the final generic perturbation will not
disturb this comparison.
\begin{itemize}
\item If $F$ comes from a longest word of length at least
two, take the all-ones direction.
\item If $F$ is a singleton or an alternating word with
positive coefficient on a class different from $S_0$,
decrease only $S_0$. Then $F$ does not decrease and all
candidates decrease strictly.
\item If $F=S_0$, increase every other coordinate and
leave $S_0$ fixed.
\item Otherwise $F=k S_0-(k-1)U$ with $S_0(X)>U(X)$.
Decrease only $U$. A tied candidate using the same $U$
must have the same $k$, by the strict inequality at $X$.
\end{itemize}
Again $h(w)$ must have the value of $w$, proving the
contradiction. Inversion and the join of the one-sided
relations prove generation for the remaining sides.

The module assertion for any chamber with constant
partitions follows from \cite[Theorem~6.3]{SeriesIV}.
\end{proof}

\begin{example}\label{ex:triangle}
Let $m_{st}=4$, $m_{tu}=5$ and $m_{su}=\infty$.
Write $a=L(s)$ and $b=L(t)=L(u)$. The word
$sts\,us\,[u,t]_5$ has exactly two reduced expressions,
interchanged by the final braid. Neither contains a factor
$w_{\{s,t\}}$. The factors $sts$ and $[t,u]_5$ have values
$2a-b$ and $5b$ when $a>b$, and the maximum of these two
is the value of the word. It shares the right cell of its
prefix $sts$ exactly on the side $a\ge3b$, locally.
\end{example}

\subsection{The exact positive arrangement for complete graphs}
\label{sub:completefan}

\begin{corollary}\label{cor:completefan}
For a complete graph, retain a hyperplane of equality of
two distinct forms from Section~\ref{sub:markers} just when
both are active at some positive real point on that hyperplane.
This gives the smallest arrangement on the positive domain.
Every retained comparison is forced by the two-sided
partition alone.
\end{corollary}
\begin{proof}
The comparisons between distinct singleton forms are retained.
Hence activity is fixed on each facet. If the relative order
of two active forms changes, the segment between two real
realizations meets their equality while both are active,
since the activity conditions are strict. The same reasoning
applies to ordered weights by finite tests. Thus all active
comparisons are fixed. The proof of Theorem~\ref{th:positive}
works for this arrangement, or one may group the incident
chambers of the finer one.

Conversely at an active tie the two elements giving the
forms belong to the same two-sided cell by
\cite[Theorem~8.2]{XieComplete}. An open part of the
hyperplane consists of such ties. At nearby points off
the hyperplane the two elements have different values,
so they lie in different cells. A finite arrangement
omitting this hyperplane cannot have constant partitions
on all its facets.
\end{proof}

\subsection{Which simple steps can be lost?}\label{sub:exchange}

The shortest-prefix property used above need not be
assumed for the next test. Suppose every finite standard
parabolic has rank at most two, the integral hypothesis
holds at positive weights, and the value is given by
\eqref{eq:factors} there. For each word $w$ take the
forms of its factors in Section~\ref{sub:markers},
using both orientations of the even alternating words.
Discard the zero form when $w\ne1$. We refer to a form
as attaining at $X$ if it gives $\ba_X(w)$. In this
subsection $X$ is strictly positive. Use the arrangement
of all comparisons of the forms, with the coordinate
hyperplanes. The detection theorem
\cite[Theorem~3.1]{SeriesII} and Lemma~\ref{lem:sign} show that the formulas and the arrangement
work for ordered points as well.

\begin{lemma}\label{lem:exchange}
Let $w=x\cdot s$, and denote by $S_0$ the coordinate
form of $s$. Every form occurring for $w$ but missing
for $x$ has one of the forms in~\eqref{eq:newforms}.
Here $T$ ranges over the coordinates different from
$S_0$. The list is
\begin{equation}\label{eq:newforms}
  S_0,\qquad mS_0,\qquad j(S_0+T),\qquad kS_0-(k-1)T .
\end{equation}
Here $m\ge2$ is an exponent inside the class of $s$,
and $2j\ge2$ and $2k\ge4$ are exponents between the two
indicated classes.
\end{lemma}
\begin{proof}
In a reduced expression of $w$ exhibiting the factor,
the exchange condition deletes one letter to give a
reduced expression of $x$. If the letter is outside the
factor, the form is still present. The deleted letter
is conjugate to $s$, by cancelling around its position.
In an alternating factor it cannot be internal, because
then two equal adjacent letters would remain. For an
alternating word of length one short of an even
exponent, both ends carry the positive coefficient.
For a longest word on two different classes the exponent
is even. These facts give the list.
\end{proof}

\begin{theorem}[A test for a single step]\label{th:loststep}
Let $w=x\cdot s$ and $\ba_X(w)=\ba_X(x)>0$. Then $x,w$
are in different right cells in \emph{every} incident
positive chamber if and only if the following two conditions
hold together.
\begin{enumerate}
\item All attaining forms for $x$ are a single form
$mS_0$ with $m\ge3$.
\item For some other class $T$ there are two attaining
forms for $w$ given by
\begin{equation}\label{eq:resonance}
       j(S_0+T),\qquad kS_0-(k-1)T,
       \qquad j<m<2j,\qquad k>m,\qquad
                  m(k+j-1)=j(2k-1).
\end{equation}
\end{enumerate}
Thus $2j,2k$ must both occur as exponents between
the same two classes. The two pairs of generators need
not share an endpoint.
\end{theorem}
\begin{proof}
By (H1) the step is preserved whenever the two chamber
values agree. All forms for $x$ occur also for $w$.
Suppose first that an attaining form $F$ for $x$ differs
from every $mS_0$ with $m\ge2$. We find a direction
making it dominate every new form tied at $X$. This
suffices because old forms attaining a still larger
value would preserve the step too. We use a final generic
perturbation after obtaining strict inequalities against
all distinct new forms.

If the coefficient of $S_0$ in $F$ is nonpositive,
decrease only $S_0$. If $F=j(S_0+T)$, increase $T$
alone. A tied new longest form involving the same $T$
would be identical. If $F=S_0$, no longest form in
\eqref{eq:newforms} is tied by positivity. Increase
all the other coordinates. Finally suppose
$F=hS_0-(h-1)U$ with $h\ge2$. Its value is at least
$S_0(X)$ since the factor contains the heavy letter.
In case of equality we can use that singleton instead.
Otherwise $S_0(X)>U(X)$. First decrease all coordinates
by the same amount to suppress all longest forms.
Within the remaining tie decrease $U$ alone. A tied
form using the same light coordinate has the same $h$.
This proves the assertion in all these cases.

It remains that the only attaining form for $x$ is
$mS_0$ for some $m\ge2$. Fix $S_0$ in the perturbation.
For each $T$ lower it if a new longest form involving
$T$ ties, and raise it if a new alternating form involving
$T$ ties. These choices work simultaneously unless
both kinds occur for the same $T$. In that case the
equalities at $X$ give
\[
  jT(X)=(m-j)S_0(X),\qquad
      (k-1)T(X)=(k-m)S_0(X).
\]
Thus $0<T(X)<S_0(X)$, giving~\eqref{eq:resonance}
and forcing $m\ge3$. Conversely the deviations of the
two forms in~\eqref{eq:resonance} from $mS_0$ are
opposite positive multiples of one another. In every
incident chamber one is strictly larger than $mS_0$,
the value of $x$ throughout that chamber. This proves
both directions.
\end{proof}

\subsection{Shortest prefixes for the rank-two factor maximum}
\label{sub:geomdiamond}

Assume that all finite standard parabolics have rank at
most two. At a strictly positive point $X$, write $m_X(y)$
for the maximum in~\eqref{eq:factors}, without assuming
the identity with $\ba_X(y)$. This agrees with
\eqref{eq:Gmax} by the finite dihedral formula. Join two
elements by an edge if they differ by right multiplication
by a simple reflection and have equal maximum. We prove
that each component has a shortest element which is a
prefix of every member. For the geometric proof we may
take $X$ integral by Lemma~\ref{lem:sign}, since only the
comparisons of the finitely many factor forms matter.

Use the polygonal complex of Section~\ref{sub:davpolygon}.
Here a gallery to $y$ is a reduced edge path from
$1$ to $y$. Denote its set of walls by $\mathcal W(y)$,
so that $v$ is a prefix of $y$ precisely when
$\mathcal W(v)\subseteq\mathcal W(y)$.
Call the side of a wall containing $1$ its initial side,
and the other its final side. Write $a$ for the weight
of a wall $A$ when no confusion arises.

Say a centre $O$ \emph{occurs in $y$} if some gallery
to $y$ traverses half the boundary of its polygon. This
gives a longest factor, so the sum of the weights of the
walls through $O$ is at most $m_X(y)$. A wall outside
$\mathcal W(y)$ then misses the polygon, which lies on
its initial side. If two walls are crossed in opposite
orders by two galleries to $y$, their intersection occurs
in $y$. Indeed some braid move between these galleries
must reverse their order, and this move uses the polygon
of intersection. Thus if $O$ occurs, every gallery to
$y$ crosses its $n$ walls in the order given by the
half-boundary or its reverse. Changing the order of
any two reverses the entire list.

Here are two complementary angle bounds. Suppose that
$m_X(y)\le E$ with $E>0$.
\begin{enumerate}
\item
At a centre occurring in $y$, any angle between rays
of distinct walls $A,B$ of weights $a,b$ satisfies
\begin{equation}\label{eq:angcost}
                \theta\ \ge\ \frac{\pi(a+b)}{2E}.
\end{equation}
This is strict if the sum of the wall weights at the
centre is less than $E$. Indeed the $n$ diameters are
spaced at intervals $\pi/n$ modulo $\pi$. For consecutive
directions the sum of all weights is $n(a+b)/2$, since
the weights are constant or alternate. For nonconsecutive
directions use $\theta\ge2\pi/n$ and the fact that each
weight occurs at least $n/2$ times.
\item
Suppose a gallery to $y$ exhibits an active factor
attaining $E$ in a polygon with centre $Z$. We consider
factors of length at least two. Mark the walls crossed
in this factor. For a longest word these are all walls
at $Z$. For an alternating factor of length $2k-1$
with exponent $2k$, the full centre cannot occur in $y$,
since its longest word would exceed $E$. Thus all
galleries to $y$ preserve the order of the marked walls
in this case. In either case if $A,B$ are the first
and last marked walls in a gallery, the angle at $Z$
between $A$ towards the initial side of $B$ and $B$
towards the final side of $A$ satisfies
\begin{equation}\label{eq:angattain}
                \theta\ \ge\ \pi-\frac{\pi(a+b)}{2E}.
\end{equation}
For the longest word this is $\pi-\pi/n$, by taking
the first and last midpoints on the half-boundary.
For the shorter word it is $\pi-\pi/k$, where
$a=b$ and $E=ka-(k-1)c<ka$ with $c$ the light weight.
\end{enumerate}

\begin{lemma}\label{lem:angpull}
In the second situation above, if the marked walls all
belong to $\mathcal W(v)$ for a prefix $v$ of $y$, then
$v$ admits the same attaining factor in this polygon.
\end{lemma}
\begin{proof}
In a gallery exhibiting the factor let $u$ be the vertex
at its end. It suffices that $u$ be a prefix of $v$.
Otherwise a wall $P$ crossed before the factor is crossed
after all the marked walls in a gallery through $v$.
It meets each of them at a centre occurring in $y$.
It does not pass through $Z$. Indeed this would require
the full centre in the shorter case, and all walls there
are already marked in the longest case.

The directions at $Z$ to these intersections lie in an
open semicircle. Let $b_0$ be the nearest point of $P$ to $Z$. It exists
by the projection theorem for closed convex subsets of
complete $\mathrm{CAT}(0)$ spaces
\cite[Ch.~II.2]{BridsonHaefliger}. Here completeness also
follows from local finiteness and the finite set of polygon
shapes in finite rank. For $b_1\in P$,
comparison along $[b_0,b_1]$ at fraction $t>0$ gives
\[
 d(Z,b_0)^2\le (1-t)d(Z,b_0)^2+t d(Z,b_1)^2
                  -t(1-t)d(b_0,b_1)^2 .
\]
Subtracting $d(Z,b_0)^2$, dividing by $t$ and letting
$t$ decrease to zero gives
$d(Z,b_1)^2\ge d(Z,b_0)^2+d(b_0,b_1)^2$. Thus the
direction to $b_1$ makes angle less than $\pi/2$ with
the direction to $b_0$.

Use all $n$ marked lines in the longest case and the $k$
heavy lines in the shorter case. These are equally spaced
modulo $\pi$. The extreme two rays of the chosen lines
in the semicircle therefore make angle $\pi-\pi/n$ or
$\pi-\pi/k$, respectively. For their weights $a,b$
this angle is at least $\pi-\pi(a+b)/(2E)$, by the same
calculation as in~\eqref{eq:angattain}. In the triangle
with the corresponding two intersections and $Z$,
the angles at $P$ sum to at least
$\pi(a+b+2X(P))/(2E)$ by~\eqref{eq:angcost}, where
$X(P)>0$ denotes its weight. This is impossible.
\end{proof}

\begin{theorem}\label{th:angdiamond}
Let $r,s$ be distinct right descents of $y$ and put
$K=\{r,s\}$, $p=yw_K$. Then
\[
 m_X(yr)=m_X(ys)=m_X(y)
       \quad\Longrightarrow\quad m_X(p)=m_X(y).
\]
Consequently each component of the graph above has
a unique shortest member. It is a prefix of all its
members and its proper prefixes have strictly smaller
value.
\end{theorem}
\begin{proof}
Write $E=m_X(y)$ and suppose the premise holds with
$m_X(p)<E$. Let $O$ be the centre of the terminal polygon
$pW_K$. Denote the two neighbours of $p$ in this polygon
by $u,v$, and the walls dual to $pu,pv$ by $M,N$, with
weights $\mu,\nu$. Consider the half-boundary from $p$
to $y$ starting through $u$, and stop one edge before
$y$ at $y_1$. The other choice gives $y_2$. Thus
$\{y_1,y_2\}=\{yr,ys\}$.

We show first that an attaining factor in $y_1$ is
already present in $u$. An attaining singleton would
have to be crossed in the terminal polygon, which is
impossible since its other walls have positive weight
and their total including this one is at most $E$.
Take the centre $Z$ and marked walls of an attaining
factor of length at least two in $y_1$. We have $Z\ne O$.
Indeed the last wall of the half-boundary is missing in
$y_1$, and a shorter alternating factor at $O$ would
be strictly below the full value there. By
Lemma~\ref{lem:angpull} some marked wall is outside
$\mathcal W(p)$, so it passes through $O$. At most one
can do so since $Z\ne O$. Call it $D$. In a gallery
through $p,u$ to $y_1$ this is the last marked wall.
Write $A$ for the first, which belongs to $\mathcal W(p)$.

Suppose $D\ne M$. Then $M$ must precede $D$ in every
gallery to $y_1$, since their order cannot reverse
without the full terminal polygon. Also $M$ misses the
polygon at $Z$, since it already meets $D$ at $O$. In
a gallery exhibiting the factor in $y_1$ it must therefore
precede $A$. Hence $C=M\cap A$ occurs in $y_1$ by the
change of order. It lies on the initial side of $D$,
since otherwise a gallery exhibiting $C$ would cross
$D$ before $M$. The centre $O$ lies on the final side
of $A$ by the gallery through $p$. In triangle $COZ$
the bounds~\eqref{eq:angcost} at $C,O$, applied to
$y_1,y$, and~\eqref{eq:angattain} at $Z$ give an
angle sum at least
\[
 \frac{\pi(\mu+a)}{2E}+\frac{\pi(\mu+d)}{2E}
                   +\pi-\frac{\pi(a+d)}{2E}>\pi ,
\]
where $a,d$ are the weights of $A,D$. Thus $D=M$.
All marked walls belong to $\mathcal W(u)$ and
Lemma~\ref{lem:angpull} proves the assertion. The same
argument applies on the other side.

Consequently we have attaining factors in $u$ and $v$
with centres $Z_1,Z_2$ and first and last marked walls
$A,M$ and $B,N$, respectively, in the galleries through
$p$. Write $a,b$ for the weights of $A,B$. Both $A,B$
lie in $\mathcal W(p)$, so $O$ lies on their final sides.
Also $Z_1$ lies on the initial side of $N$, and $Z_2$
on the initial side of $M$. Indeed the corresponding
galleries do not cross those walls and neither wall can
pass through the indicated centre since $M,N$ already
meet at $O$.

If $A=B$, triangle $OZ_1 Z_2$ has angles with sum at
least
\[
 \frac{\pi(\mu+\nu)}{2E}+
 \left(\pi-\frac{\pi(a+\mu)}{2E}\right)+
 \left(\pi-\frac{\pi(a+\nu)}{2E}\right)
                         =2\pi-\frac{\pi a}{E}>\pi ,
\]
since either nonsingleton factor has $E>a$.
The two centres $Z_1,Z_2$ are distinct, for
otherwise $M,N$ would meet there as well as at $O$. Thus
$A\ne B$.

Choose a gallery to $u$ exhibiting the first factor with
$M$ last among its marked walls. For a longest factor
use the appropriate half-boundary, and for a shorter
factor the order is fixed. We claim that $B$ precedes
the entire factor. If $B$ follows
$M$, the reversal from the gallery through $p$ makes
$D'=M\cap B$ a centre occurring in $u$, on the initial
side of $N$. In triangle $OD'Z_2$ the angles at $O,D'$
are at least $\pi(\mu+\nu)/(2E)$ and $\pi(\mu+b)/(2E)$.
At $Z_2$ we have the bound $\pi-\pi(b+\nu)/(2E)$,
giving a contradiction. If $B$ is itself a marked wall
of the first factor, take $D'=Z_1$ in this triangle.
For a longest factor the same bounds hold. For a shorter
alternating factor $\mu$ is its heavy weight, so $\mu\ge b$.
The bounds at $O,Z_2$ alone sum to at least $\pi$ and
the angle at $Z_1$ is positive. This proves the claim.

Thus $B$ precedes $A$ in a gallery to $u$ before $M$
is crossed. Its prefix through these two walls has all
separating walls in $\mathcal W(p)$, so extends to a
gallery to $p$. Interchanging the roles of $u,v$ gives
the reverse order in a gallery to $p$. Therefore
$C=A\cap B$ occurs in $p$, on the initial sides of
$M,N$. In particular $C$ differs from $Z_1,Z_2$,
and both are distinct from $O$. In the quadrilateral $O Z_1 C Z_2$ the respective
angle bounds are
\[
 \frac{\pi(\mu+\nu)}{2E},\qquad
 \pi-\frac{\pi(a+\mu)}{2E},\qquad
 \frac{\pi(a+b)}{2E},\qquad
 \pi-\frac{\pi(b+\nu)}{2E}.
\]
They sum to $2\pi$, and the bound at $C$ is strict
since $m_X(p)<E$. This contradiction proves the
implication.

Finally direct each edge of the graph towards its shorter
endpoint. Any two reductions at a vertex can now be
continued to a common prefix at the same value by the
implication and monotonicity on prefixes. Thus Newman's lemma \cite{Newman}, recalled in
Section~\ref{sub:weight}, gives a common terminal vertex
for all maximal reduction sequences from a given vertex. It is constant on edges, hence on components.
Any proper prefix of this vertex at equal value would
allow a further reduction.
\end{proof}
\begin{lemma}\label{lem:angsuffix}
If $y$ ends in an active factor $d$ attaining $m_X(y)$,
then $\mathcal R(y)=\mathcal R(d)$.
\end{lemma}
\begin{proof}
We need only consider a terminal pair of descents and a
factor having just one right descent. A singleton cannot
attain the maximum because the terminal polygon has
larger total weight. For a shorter alternating factor,
write $Z$ for its centre, $A,D$ for its first and last
walls, and $O$ for the terminal polygon centre. The full
value at $Z$ would be too large, so $O\ne Z$. The final
wall $D$ belongs to both polygons. Choose a different wall
$M$ of the terminal polygon. In the gallery ending in $d$,
$M$ precedes $A$, since $M$ misses the polygon at $Z$.
In a gallery ending in the half-boundary at $O$ and with
the same last edge, $A$ precedes $M$. Deleting the last
edge from both galleries shows that $C=M\cap A$ occurs
in the shorter word, on the initial side of $D$. As $O$
is on the final side of $A$, triangle $COZ$ gives exactly
the first angle contradiction of
Theorem~\ref{th:angdiamond}.
\end{proof}

\begin{corollary}\label{cor:angjoin}
At a positive point $X$ the right components for $m_X$
are the join of the corresponding components in the
incident positive chambers of the factor comparison
arrangement.
\end{corollary}
\begin{proof}
A chamber step at equal maximum remains at equal maximum
on the boundary by continuity. In each component the
shortest prefix of Theorem~\ref{th:angdiamond}, if
nontrivial, ends in an attaining factor, since the
prefix through any such factor has the same value.
Thus the proof of Theorem~\ref{th:positive} applies
with $m_X$ throughout, using Lemma~\ref{lem:angsuffix}
for~\eqref{eq:Rsuffix}. Every step may be replaced by
a path among the prefixes of its longer endpoint, as
the induction there only uses shortenings to proper
prefixes. Lemma~\ref{lem:sign} realizes the required
directions at integral points.
\end{proof}

\begin{corollary}\label{cor:arithmetic}
Suppose all finite standard parabolics have rank at most
two. Assume the integral hypothesis and~\eqref{eq:factors}
at positive integral weights, and suppose right cells
there are connected by right simple steps. Then A and B
hold on the positive domain.
\end{corollary}
\begin{proof}
By {\rm(H1)} the components just considered are exactly
the right cells. The last assertion of
Theorem~\ref{th:angdiamond} gives the shortest prefixes.
Each nonidentity shortest prefix ends in an attaining
factor, since any such factor gives the same value to
the prefix through it. These assertions pass to ordered
points by finite realization. Apply the proof of
Theorem~\ref{th:positive} and \cite[Theorem~6.3]{SeriesIV}.
\end{proof}

\begin{corollary}\label{cor:guilhotpositive}
Suppose all finite standard parabolics have rank at most
two. Assume just the component description of~\eqref{eq:Gmax}
for positive integral weights. Then the strictly positive
integral version of \cite[Conjecture~4.3]{Guilhot} holds.
\end{corollary}
\begin{proof}
The maximum in~\eqref{eq:Gmax} is the same finite
maximum by the dihedral formula. Its level sets are
constant on facets of the comparison arrangement.
Use Corollary~\ref{cor:angjoin}, inversion and the
join of the two one-sided relations.
\end{proof}

\begin{example}\label{ex:lostedge}
Let $m_{rs}=3$, $m_{rt}=10$, $m_{st}=4$ and take
$S_0(X)=2$ on $r,s$ and $T(X)=1$ on $t$. Set
\[
 p=w_{\{r,s\}}t s,\qquad z=p(rt)^4,\qquad
 q=srtst,\qquad x=zq,\qquad w=xs .
\]
The only braid in $x$ is the initial one on $r,s$.
Apart from this independent choice, all expressions for
$w$ are given by
\[
 z\,s r\,t s t s
 \ \longleftrightarrow\ z\,s r\,s t s t
 \ \longleftrightarrow\ z\,r s\,r t s t=(zr)q .
\]
Indeed these words admit only the displayed moves and the
initial braid, and no cancellation. Thus they are reduced
by the word property. The only attaining form in $x$ is
$3S_0$. In $w$ the final longest word on $s,t$ gives
$2S_0+2T$, while $(rt)^4r$ gives $5S_0-4T$. All three
give six, and there is no larger value. Hence this edge
is lost in every incident chamber.

Figure~\ref{fig:detour} gives an eleven-step path. Delete $q$ from $x$ one
letter at a time and append $r$ to $z$. For $2T>S_0$
near the wall all these prefixes have value $3S_0$.
Then append $q$ to $zr$. For $2T<S_0$ near the wall
these prefixes all have value $5S_0-4T$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.46cm,y=1cm,>=Stealth,font=\small]
\foreach \i/\j/\u in {0/1/s,1/2/r,2/3/t,3/4/s,4/5/t}{
   \draw[<-,semithick] (\i,0) -- node[above=1pt] {$\u$} (\j,0);
   \draw[->,semithick] (\i,-1.65) -- node[below=1pt] {$\u$} (\j,-1.65);
}
\draw[->,semithick] (0,0) -- node[right] {$r$} (0,-1.65);
\draw[densely dashed,->] (5,0) -- node[left] {$s$} (5,-1.65);
\foreach \i in {0,...,5}{
   \fill (\i,0) circle (1.35pt);
   \fill (\i,-1.65) circle (1.35pt);
}
\node[left=4pt] at (0,0) {$z$};
\node[left=4pt] at (0,-1.65) {$zr$};
\node[right=4pt] at (5,0) {$x=zq$};
\node[right=4pt] at (5,-1.65) {$w=(zr)q$};
\node at (2.5,-.48) {$2T>S_0 \qquad 3S_0$};
\node at (2.5,-1.17) {$2T<S_0 \qquad 5S_0-4T$};
\end{tikzpicture}
\caption{The dashed step in Example~\ref{ex:lostedge} is lost on
both sides of $2T=S_0$. The upper row and the step labelled
$r$ on the left keep value $3S_0$ in the first chamber.
The lower row keeps value $5S_0-4T$ in the other.}
\label{fig:detour}
\end{figure}

\begin{example}\label{ex:resonance}
The smallest numerical possibility in~\eqref{eq:resonance}
has $m=3$, $j=2$, $k=5$ and $2T(X)=S_0(X)$.
Indeed $k=4$ would force $m=3$, $j=2$ and violate the
last equality. Take four generators $r,s,t,u$ with
\[
 m_{rs}=3,\quad m_{rt}=4,\quad m_{st}=10,\quad
 m_{su}=2,\quad m_{tu}=4,\quad m_{ru}=\infty .
\]
Taking $S_0$ on $r,s$ and $T$ on $t$, the list contains
$3S_0$, $2S_0+2T$ and $5S_0-4T$. No test of whether these
forms occur together at one step is needed. In fact the hypotheses of
Corollary~\ref{cor:arithmetic} follow from parabolic
reduction in this example.
Both maximal $2$-spherical subsets are infinite
nonaffine triangles, so Proposition~\ref{prop:factor}
applies to each. Use \cite[Theorem~4.8]{SeriesV} to obtain
the integral hypothesis and the same factor formula.
Each parabolic move there lifts a chain of right simple
steps in a parabolic right cell.

More generally this verifies the hypotheses of
Corollary~\ref{cor:arithmetic} for all finite-rank systems
with spherical subsets of rank at most two
and $2$-spherical subsets of rank at most three.
For the affine triangles use Section~\ref{sub:affinput}
in types $\widetilde C_2,\widetilde G_2$ and the complete
graph case in type $\widetilde A_2$. The same argument
allows maximal $2$-spherical subsets of any rank with no
commuting pair.
\end{example}

\subsection{Concatenation at an attaining factor}\label{sub:geomconcat}

Keep the positive rank-two factor maximum and the wall
notation of Section~\ref{sub:geomdiamond}. We will use the
following consequence of Lemma~\ref{lem:angpull}. No wall
can change from preceding all the marked walls of an
attaining nonsingleton factor to following all of them in
another gallery to the same element. Indeed the intersections
with the marked walls would all occur, contrary to the
open semicircle argument in that proof. The same observation
applies to galleries between arbitrary vertices by left
translation.

\begin{theorem}\label{th:geomconcat}
Let $d$ be a nonidentity active factor of value $E=F_X(d)$,
and suppose
\[
 m_X(p\cdot d)=m_X(d\cdot q)=E .
\]
For $d$ a singleton assume also $m_X(p)<E$.
Then $p d q=p\cdot d\cdot q$ and $m_X(p d q)=E$.
In particular the conclusion holds if $p\cdot d$ is
shortest in its right component.
\end{theorem}
\begin{proof}
First let $d=s$ be a singleton and mark this occurrence
of $s$. Before the first braid or cancellation involving
the mark, all moves take place separately in $p$ and $q$.
Cancellation at the mark is impossible by the two given
length additions. A braid with the mark at one end
would give a longest factor of value greater than $E$
in one of the two given words. An internal occurrence
would have a preceding letter $t$ in $p$, with
$X(t)<E=X(s)$. The exponent is then even, say $2k\ge4$,
and the mark is in position two in the braid since
$p$ contains no $s$. But $s q$ would have a factor of
value $kE-(k-1)X(t)>E$. Thus the mark cannot move.
The word property gives reduction and shows that the
only remaining possible excess is a shorter alternating
factor across the mark. Its heavy letter would have to
be $s$, since a different heavy letter in that factor
would have weight greater than $E$. As $p$ contains
no $s$, the factor would already occur in $s q$.
This proves the singleton case.

Now suppose $\ell(d)\ge2$. We induct on
$\ell(p)+\ell(q)$, the cases of an empty side being
immediate. Removing the first letter of $p$ or the last
letter of $q$ leaves the hypotheses in force, by factor
inclusion. Hence both truncations are reduced with
maximum $E$. If appending the last letter to the right
truncation decreases length, its wall must have been
crossed in $p$, by reduction of $d q$. In a gallery
to the right truncation ending in the descending
letter this same wall is crossed after all the marked
walls of $d$. This contradicts the preceding observation.
Thus $x=p\cdot d\cdot q$.

Suppose $m_X(x)=E'>E$. Write $A,L$ for the first and
last walls of the displayed gallery to $x$, of weights
$a,l$, and $O$ for the centre of the displayed copy of
$d$. We view the left truncation as starting just after
the first edge and the right truncation as ending just
before the last. Both have maximum $E$. In every gallery
to $x$ we can delete the crossing of $L$ by exchange to
obtain a gallery of the right truncation. Geometrically
this keeps the portion before that crossing unchanged
and reflects the remainder across $L$. Deleting the
crossing of $A$ similarly preserves the portion after it
in a gallery of the left truncation.

Every occurrence of a factor of value greater than $E$
must therefore mark both $A$ and $L$. Indeed, if one
of the two crossings is absent from the factor, deleting
it leaves the whole factor in the corresponding truncation.
In particular a singleton cannot give this excess. The
full centre $O$ cannot occur if $d$ is a shorter alternating
word. Such a full word would exceed $E$, yet at most
one wall there is outside the marked list of $d$.
Thus in every gallery to $x$ the old marked walls retain
their order up to reversal, by the braid observation of
Section~\ref{sub:geomdiamond}.

Choose a gallery exhibiting a factor $f$ of value $E'$,
with centre $Z$. Its first and last marked walls may be
taken to be $A,L$, in this order. Indeed their positions
are extreme in the original gallery, and if the marked
order is reversed in the exhibiting gallery we can use
the other half-boundary. For a shorter alternating word
the order cannot reverse since the full value would
exceed $E'$. We have $Z\ne O$, since $A,L$ are distinct
and at most one wall at $O$ is unmarked by $d$.
Let $H,M$ be the first
and last old marks in this new gallery, with weights
$h,b$, respectively.

The old marks cannot all precede $f$. Otherwise deleting
$L$ preserves all these crossings and places $A$ after
them, contrary to the observation at the start of this
subsection applied to the right truncation. Similarly
they cannot all follow $f$, by deleting $A$. At most
one old mark belongs to $f$, since the two centres
differ.

If $H$ precedes $f$, then $C=H\cap A$ occurs in the
right truncation. Indeed $H,A$ reverse order there.
In particular $C$ is on the initial side of $L$.
We have $C\ne O$, since $A$ is not an old mark and
in the shorter case the full polygon at $O$ would
exceed $E$. Also $C\ne Z$, since the full polygon at
$Z$ has value at least $E'$. We
claim it is also on the initial side of $M$. Otherwise
in a gallery to the right truncation exhibiting $C$,
$M$ precedes $H$, so $H$ is last among the old marks.
Choose the half-boundary at $C$ with $H$ before $A$.
No other old mark passes through $C$. Thus $A$ follows
all the old marks, again impossible. Likewise, if $M$
follows $f$, then $U=M\cap L$ occurs in the left
truncation, differs from $O$ and $Z$, and lies on the
final sides of $A$ and $H$. For the
last assertion, if $U$ were on the initial side of $H$,
choose the half-boundary there with $L$ before $M$.
Then $M$ precedes $H$, so is first among the old marks,
placing $L$ before all of them.

Suppose first that $H$ precedes $f$ and $M$ follows
it. Then $C\ne U$, since $U$ lies on $L$ and $C$
does not. The preceding side determinations give the respective
lower bounds for the angles of quadrilateral $O C Z U$
\[
 \pi-\frac{\pi(h+b)}{2E},\qquad
 \frac{\pi(h+a)}{2E},\qquad
 \pi-\frac{\pi(a+l)}{2E'},\qquad
 \frac{\pi(b+l)}{2E}.
\]
Here we used~\eqref{eq:angattain} at $O,Z$ and
\eqref{eq:angcost} in the two truncations at $C,U$.
The sum is greater than $2\pi$.

It remains, up to reversing the word, that $H$ is
shared by $d,f$ and $M$ follows $f$. In triangle $O Z U$
the angle at $O$ is at least $\pi-\pi(h+b)/(2E)$
since $Z$ is on the initial side of $M$ and $U$ on
the final side of $H$. Indeed $M$ follows $f$ and
cannot pass through $Z$ as it already meets $H$ at
$O$. At $U$ the bound is
$\pi(b+l)/(2E)$. We show the angle at $Z$ is greater
than $\pi(h-l)/(2E)$. This is immediate for $h\le l$.
Otherwise $f$ must be a full word of even exponent
$2j$, since $L$ is its last wall and is lighter than
$H$. The shared wall is internal, so $j\ge2$.
Deleting $L$ leaves a shorter alternating word in
the right truncation, whence
\[
             j(h-l)+l\le E,\qquad
             \frac{\pi}{2j}>\frac{\pi(h-l)}{2E}.
\]
The angle at $Z$ is at least $\pi/(2j)$, proving the
claim. The three angles now sum to more than $\pi$.
This rules out every possible excess and proves the
theorem.
\end{proof}

\begin{lemma}\label{lem:uniqueactsuffix}
At a strictly positive weight an element has at most one
active suffix attaining its factor maximum.
\end{lemma}
\begin{proof}
The assertion is clear for the identity. If $y$ has two
right descents, Lemma~\ref{lem:angsuffix} forces the
longest word on this pair. If its only right descent is
$s$, a singleton suffix cannot tie with a shorter
alternating suffix, since the latter has value strictly
greater than $X(s)$.

Suppose then that $y$ has two different attaining suffixes
$[s,i]_{2k-1}$ and $[s,j]_{2l-1}$ with $k,l\ge2$.
Let $Z_i,Z_j$ be their polygon centres and $D$ the wall
of the common last edge. These polygons are distinct
since $i\ne j$. The segment $Z_i Z_j$ runs in $D$ through
the midpoint of that edge, by the wall tree description.
Let $A,B$ be the first walls of the respective suffixes.
Neither passes through the other centre, since otherwise
it would meet $D$ twice. In a gallery ending in the
first suffix $B$ therefore precedes $A$, and in one
ending in the second $A$ precedes $B$. Delete the last
edge from both galleries. Thus $C=A\cap B$ occurs in
$ys$ and lies on the initial side of $D$.

In triangle $CZ_i Z_j$ the rays from $Z_i$ towards
$C$ and $Z_j$ point along the first and last midpoint
directions of the first suffix. The same holds at $Z_j$
for the second suffix. The two angles are consequently
$\pi-\pi/k$ and $\pi-\pi/l$. They sum to at least
$\pi$ and the angle at $C$ is positive, a contradiction.
\end{proof}

\begin{corollary}\label{cor:geomindex}
Use $D_N,B_d,U_d$ of Section~\ref{sub:crit} with the
factor maximum $m_X$ at a strictly positive weight.
For $N>0$ the right simple-step components on the
level $N$ are precisely the sets
\[
                 b d U_d \qquad(d\in D_N,\ b\in B_d).
\]
Every member has a unique expression $b\cdot d\cdot q$
with these conditions and $q\in U_d$. Its shortest
prefix of value $N$ is $b d$. Inversion gives the
corresponding assertion for left components.
\end{corollary}
\begin{proof}
Let $h$ be the shortest member of a right component,
as in Theorem~\ref{th:angdiamond}. A prefix of $h$
through any attaining factor has the same value, so
that factor is a suffix. Write $h=b\cdot d$. The active factors of positive value are involutions,
since the shorter alternating words have odd length and
spherical longest words are involutions. Thus
$b^{-1}\in U_d$ by inversion, and the proper prefixes
of $h$ give $b\in B_d$. Every member of the component
has the form $h\cdot q$ and factor inclusion gives
$m_X(d q)=N$, hence $q\in U_d$.

Conversely, for any such $d,b,q$,
Theorem~\ref{th:geomconcat} gives length addition and
value $N$. Its singleton hypothesis holds since $b$
is a proper prefix of $bd$. All steps from $bd$ to
$bdq$ along $q$ have value $N$, and no proper prefix
of $bd$ has this value. Thus $bd$ is the shortest
member. Theorem~\ref{th:angdiamond} determines $bd$
uniquely and Lemma~\ref{lem:uniqueactsuffix} then
determines $d$, hence also $b$ and $q$.
\end{proof}

\subsection{From the factor formula to connected cells}\label{sub:geomrow}

We isolate the only algebraic hypotheses needed to identify the
components above. Throughout this subsection all spherical
subsets have size at most two, and $X$ is strictly positive.

\begin{theorem}\label{th:geomrow}
Assume {\rm(T)} and $\ba_X=m_X$. Then {\rm(H1)--(H4)}
hold. The right cells of positive value $E$ are exactly
\[
                 p d U_d,\qquad F_X(d)=E,\quad p\in B_d ,
\]
in the notation of Section~\ref{sub:crit} with $f=m_X$.
Each product is length-additive. These are precisely the
components for right simple steps at constant $m_X$.
The assertions on the left follow by inversion.
\end{theorem}
\begin{proof}
The equality $\ba_X=m_X$ supplies the finite factors
required in \cite[Corollary~3.7]{SeriesV}, so we have
{\rm(H1)--(H4)}. The identity is alone at value zero. Fix a right cell
$D$ of value $E>0$. Choose a triple $(F,p,d)$ for $D$ as in
Section~\ref{sub:prior}, minimizing $2\ell(p)+\ell(d)$.
The finite calculation in \cite[proof of Corollary~3.7]{SeriesV}
allows us to take $d$ active. Indeed the only additional
distinguished index of positive value is $sts$ in an
unequal dihedral group with $X(s)<X(t)$. There
$st\sim_R sts$ by the dihedral value formula and
the equal-value comparison. Since $p\in W^F$, induction
lifts this equivalence to $pst\sim_R psts$ and
$ps\in W^{\{t\}}$. Thus $(\{t\},ps,t)$ has the same
cost. For an active index we can restrict $F$ to its
support, preserving the coset condition and the intrinsic
trace and value.

If $d$ is a singleton we must have $m_X(p)<E$.
Otherwise $p$ is in $D$ by (H1). Choose an active factor
$k$ of $p=b\cdot k\cdot c$ of value $E$. Then
$bk\in D$ by (H1). With $K=\operatorname{supp}(k)$
we have $b\in W^K$. For a longest factor this follows
from length addition. For a shorter alternating factor
the other possible descent of $b$ would complete a longest
word of strictly greater value. Hence $(K,b,k)$ is a
triple for $D$ of cost at most $2\ell(p)$, contradicting
minimality.

Write $F=\operatorname{supp}(d)$. The right cell of $d$
in $W_F$ is a singleton. Its ambient right cell is
exactly $d U_d$. In fact projection to the left
parabolic factor in $W_F$ maps a right cell into a
right cell, by Section~\ref{sub:parind}. Conversely
all the prefixes between $d$ and $d\cdot y$, $y\in U_d$,
have the same value. In particular $y^{-1}\in W^F$.

Put $u=t_{pd}$. The minimal-pair argument
in \cite[proof of Theorem~3.6, (3.8)]{SeriesV} gives
\[
             u^*u=n_dt_d,\qquad
     u u^*\text{ acts on the left as projection onto }D .
\]
The finite distinguished index $d$ has the same
canonical trace and value in $W$. Thus $n_d t_d$ acts
on the left as the projection onto the row $d U_d$.
Consequently left multiplication by $u$ is a surjective
integral isometry from the span of $d U_d$ to the span of
$D$, with inverse given by $u^*$. This uses the trace
inner product of {\rm(H3)}. Here the finite level in
$W_F$ at $E$ consists of $d$ alone, so
\cite[Lemma~3.2, (3.3)]{SeriesV} gives
\[
       u t_{d y}=n_d [v^0](T_p c_d T_y)
                           \qquad(y\in U_d).
\]
By Theorem~\ref{th:geomconcat} the index $p d y$ has
value $E$ and the product is reduced. Its coefficient
on the right is $n_d$ by triangularity. Since the norm
is one, there is no other term. Surjectivity now gives
$D=p d U_d$. This also proves that $p d$ is its unique
shortest member and is a prefix of every member.
A proper prefix of $p d$ at value $E$ would belong to
this same cell, which is impossible. Thus $p\in B_d$.

These elements form a connected set under equal-value
right steps. Every such step belongs to a single cell by
{\rm(H1)}. Corollary~\ref{cor:geomindex} therefore gives
the converse and the uniqueness of the displayed indices.
\end{proof}

\section{The degree bound in dimension two}\label{sec:twod}

We apply the diagonal criterion and the reduction to
$2$-spherical parabolics recalled in Section~\ref{sub:prior}.
The issue is a $2$-spherical system of rank at least four
containing a commuting pair. Depending on the last new
letter of a reduced expression, one of two root estimates
of \cite[\S5]{SeriesV} excludes a shortest violation.

\subsection{The positive theorem and its specialization}\label{sub:gramend}

\begin{theorem}[Cells in dimension two]\label{th:twod}
Suppose every finite standard parabolic has rank at
most two. At positive integral weights Lusztig's P1--P15
hold. At every nonnegative ordered weight $L$ we have
{\rm(H1)--(H4)} and
\begin{equation}\label{eq:gramend}
                 \ba_L(w)=m_L(w).
\end{equation}
Here $m_L$ is the intrinsic maximum of~\eqref{eq:Gmax}.
It is computed by the forms of Section~\ref{sub:markers},
including both orientations of the shorter alternating
words at zero. At positive ordered weights the right
cells are the sets $b d U_d$ of Theorem~\ref{th:geomrow}
and the identity cell. In particular Conjectures A and B
hold on the positive domain. The factor comparison arrangement, with sign images
and coordinates, gives A{\rm(a)}, refinement and the
integral filtrations of \cite[Theorem~6.3]{SeriesIV}
on the entire parameter space.
\end{theorem}

\begin{proof}
Start with positive integral weights. By \cite[Theorem~4.8]{SeriesV} it is enough for the properties
and the value formula to treat 2-spherical systems.
Indeed every spherical factor in a maximal 2-spherical
parabolic is a spherical factor in $W$, and each
spherical subset lies in such a parabolic. Thus the
iterated maximum in \cite[(4.13)]{SeriesV} is exactly $m_L$.

Use induction on the rank of the 2-spherical system.
Finite groups and complete graphs are covered by
Sections~\ref{sub:markers} and~\ref{sub:affinput}.
At rank three the remaining triples have exponents
$2,m,n$ with $1/m+1/n\le1/2$. In the strict case use
\cite[Theorems~9.1--9.2]{GaoXie}. In the equality
case use the affine inputs for $\widetilde C_2$ and
$\widetilde G_2$ in Section~\ref{sub:affinput}.
In particular all the initial cases have the required
factor formula.

Let $|S|\ge4$ and suppose that $S$ contains a commuting
pair. Start the decreasing induction above both the common
degree bound and the largest spherical value. At a step
$N$ choose a shortest violation $x$ of the diagonal test
of Section~\ref{sub:prior}, if there is one. Then
\[
       m_L(x)<N,\qquad
       \deg(\mathsf T_{x^{-1}}\mathsf T_x)=N.
\] It has support $S$. Indeed, for a proper standard parabolic $W_J$,
the word property identifies its factor maximum with
$m_L|_{W_J}$. By rank induction this is its intrinsic
value function. Since canonical bases restrict, the
intersection of the discarded ideal with $\HH_J$ is
exactly its intrinsic ideal above $N$. The surviving
standard vectors in $\HH_J$ are a subset of the ambient
ones. Thus the degree of a square in $\HH_J$ is unchanged,
and the converse in \cite[Theorem~3.29]{SeriesV}
excludes $x\in W_J$.

In any reduced expression for $x$, let $r$ be the last
letter to appear for the first time. For $D=S\setminus
\{r\}$ the parabolic prefix of $x$ has full support in
$D$, since it contains the part before that first $r$.
Write $x=U\cdot y$ for this decomposition. The rank
induction gives P4, P8 and the intrinsic factor formula
in $W_D$. Hence \cite[Lemma~3.31]{SeriesV} gives an
element $z$ of full support in $W_D$ for which $y^{-1}zy$
is not length-additive. If $D$ contains a commuting pair,
this contradicts \cite[Lemma~5.2]{SeriesV}. Otherwise
$D$ has no commuting pair, $S$ has one and $|S\setminus D|=1$.
We are precisely in the situation of
\cite[Lemmas~5.3 and~5.6]{SeriesV}, which excludes the
diagonal violation also in this case.

Thus the test holds at every level. We obtain (T), P15 and
$\ba_L=m_L$ by \cite[Theorem~3.29]{SeriesV}, then
{\rm(H1)--(H4)} by \cite[Corollary~3.7]{SeriesV}. The
factor formula restricts to each standard parabolic,
giving P12. Section~\ref{sub:properties} now gives all
fifteen properties. This completes the rank induction.

For a nonnegative ordered weight $X$,
\cite[Theorem~4.7]{SeriesII} gives (T) and parabolic
equality. By \cite[Corollary~3.30]{SeriesV} every element
has a spherical factor of its own value. Monotonicity then
gives $\ba_X=m_X$. On a finite dihedral group,
\eqref{eq:height} projects the formula at a positive lift
to the one at $X$. Since all the relevant maxima are
finite, this gives the stated linear forms even when
some weights vanish. Another application of
\cite[Corollary~3.7]{SeriesV} proves {\rm(H1)--(H4)}
at $X$. In particular the integral hypothesis holds on
\emph{every} zero set.

At positive weights Theorem~\ref{th:geomrow} and
Corollary~\ref{cor:arithmetic} give the asserted cells
and generation. On each nonnegative facet of the comparison
arrangement a fixed linear form realizes the maximum for
each word. The integral hypothesis just proved includes
all nonnegative integral weights. We can therefore use
\cite[Theorem~6.1 and Corollary~5.6]{SeriesIII} on the
facets and \cite[Theorem~4.3]{SeriesIII} for their
incidences, with sign changes as in Section~\ref{sub:weight}.
The integral filtrations follow from
\cite[Theorem~6.3 and Corollary~6.4]{SeriesIV}.
\end{proof}

\subsection{Factorization on a level and the leading ring}
\label{sub:geomkl}

Fix a positive ordered weight $X$. By~\eqref{eq:gramend}
the level of value $E>0$ is $\{w:m_X(w)=E\}$. We fix $E$
and work in the section $\mathcal Q_E$ of Section~\ref{sub:prior}. Its canonical basis is
denoted by $c_w$ for $m_X(w)=E$. For $d\in D_E$ put
$F=\operatorname{supp}(d)$ and $\eta_d=h_{d,d,d}$.
The finite section on $F$ has just one basis element,
so $c_d^2=\eta_d c_d$ and $[v^E]\eta_d=n_d$.
The following gives the factorization of
\cite[Theorems~6.11 and~9.4]{XieComplete} under the
present hypotheses. We use the degree bound of
\cite[Lemma~3.2]{SeriesV} on the whole product
$T_p c_d T_y$.

\begin{theorem}\label{th:geomkl}
There are unique elements of $\HH_X$ of the form
\[
 F^d_y=T_y+\sum_{\substack{z\in U_d\\z<y}}g^d_{z,y}T_z,
 \qquad \deg g^d_{z,y}<0,\qquad
 c_d F^d_y=c_{dy}\qquad(y\in U_d).
\]
Put $E^d_p=(F^d_{p^{-1}})^*$ for $p^{-1}\in U_d$.
For all $p^{-1},y\in U_d$ one has
\begin{align}
 E^d_p c_d F^d_y
   &=n_d\sum_{m_X(z)=E}\gamma_{pd,dy,z^{-1}}c_z,
      \label{eq:geomklall}\\
 c_{pd}c_{dy}&=\eta_d E^d_p c_d F^d_y .
      \label{eq:geomklprod}
\end{align}
In particular, for $b\in B_d$ and $y\in U_d$,
\begin{equation}\label{eq:geomklone}
      c_{bdy}=E^d_b c_d F^d_y,\qquad
      t_{bd}t_{dy}=n_d t_{bdy}.
\end{equation}
Thus $c_{dy}\mapsto c_{bdy}$ is an isomorphism of right
cell modules with their indicated bases.
\end{theorem}
\begin{proof}
For $y\in U_d$ we have $y^{-1}\in W^F$ by
Theorem~\ref{th:geomrow}. In $C_dT_y$ length adds
on every standard term of $C_d$. By triangularity the
canonical coefficient at $dy$ is one, and the others
have strictly negative degree and indices below $dy$.
On passing to $\mathcal Q_E$ every surviving index is
in the right cell of $d$ by {\rm(H1)}, hence is
$dz$ for $z\in U_d$. Here $dz<dy$ implies $z<y$ by
cancelling the common reduced prefix in Bruhat order.
Inverting this triangular system gives the assertion
about $F^d_y$, since each lower interval is finite.
It also proves that the two families $c_dT_y$ and
$c_{dy}$ for $y\in U_d$ are bases of $c_d\HH_X$.

We have $E^d_p c_d=c_{pd}$ by inversion. Consequently
$E^d_p c_d F^d_y$ is bar fixed, since one can first
remove the bar on $E^d_p c_d$ and then on $c_d F^d_y$.
All the products $T_r c_d T_z$ in this expansion
have degree at most zero by \cite[Lemma~3.2]{SeriesV},
as $r^{-1},z\in U_d$. Thus the bar-fixed product has
integer coefficients, given by the constant terms of
$T_p c_d T_y$. The product identity of \cite[(3.3)]{SeriesV}, with
finite unit $n_dt_d$, gives~\eqref{eq:geomklall}.
The square of $c_d$ gives~\eqref{eq:geomklprod}.

For the cell $bdU_d$ the pair selected in the proof of
Theorem~\ref{th:geomrow} must be $(b,d)$. Its product
is the unique shortest member, and the active attaining
suffix is unique by Lemma~\ref{lem:uniqueactsuffix}.
The isometry in that proof gives the second equality
of~\eqref{eq:geomklone}, and~\eqref{eq:geomklall}
gives the first. Left multiplication by $E^d_b$
therefore induces the indicated right module isomorphism.
\end{proof}

Write $R_d=d U_d$, and for $d,f\in D_E$ set
\[
  P_{d,f}=R_d\cap R_f^{-1},\qquad
  e_d=n_d t_d,\qquad
  K_{d,f}=e_d J[E] e_f
        =\bigoplus_{x\in P_{d,f}}\Z t_x .
\]
The last equality uses the two selectors in {\rm(H3)}.
The next description extends the reduction of leading
coefficients in \cite[Theorem~6.14]{XieComplete}.

\begin{corollary}\label{cor:geomblocks}
Every element of value $E$ has a unique expression
\[
      b\cdot x\cdot a^{-1},\qquad
      d,f\in D_E,\quad b\in B_d,\quad a\in B_f,\quad
                                    x\in P_{d,f}.
\]
Conversely every such product is reduced of value $E$, and
\[
       c_{b x a^{-1}}=E^d_b c_x F^f_{a^{-1}} .
\]
The ring $J[E]$ is the ring of finitely supported matrices
with rows and columns indexed by the pairs $(d,b)$,
$d\in D_E$, $b\in B_d$. The entry in position
$((d,b),(f,a))$ belongs to $K_{d,f}$, and entries
multiply in $J[E]$. The isomorphism sends $t_{b x a^{-1}}$
to the matrix with single entry $t_x$ in that position.
Inversion acts by transpose followed by $*$ on the entries.
The distinguished index of the row $(d,b)$ is
$b d b^{-1}$ with sign $n_d$.
\end{corollary}
\begin{proof}
The right and left cells of the given element have forms
$b R_d$ and $R_f^{-1}a^{-1}$ respectively. Removing $b$
leaves an element of $R_d$ in the same left cell by
{\rm(H1)}. Removing $a^{-1}$ from this element gives
$x\in R_f^{-1}$ still in $R_d$, by the right comparison.
This proves existence, and the cell labels are unique by
Corollary~\ref{cor:geomindex}. Conversely first append
$a^{-1}$ to $x$ using Theorem~\ref{th:geomrow} on the
left. The result still lies in $R_d$, so one can prepend
$b$ by the same theorem on the right. Applying
\eqref{eq:geomklone} on the two sides gives the canonical
formula.

Set $v_{d,b}=n_dt_{bd}$. By~\eqref{eq:geomklone} and
inversion we have
\[
  t_{b x a^{-1}}=v_{d,b} t_x v_{f,a}^*,\qquad
  v_{d,b}^* v_{d,b}=e_d,\qquad
  v_{d,b} v_{d,b}^*=n_d t_{b d b^{-1}} .
\]
Here the middle equality is the isometry identity in
Theorem~\ref{th:geomrow}. The last product selects the
row $bR_d$ by the same theorem, giving the distinguished
index and its sign. For different labels $(d,b),(f,a)$
we have $v_{d,b}^* v_{f,a}=0$ by {\rm(H2)}, since $bd$
and $af$ belong to different right cells. These identities
give matrix multiplication, with no change of signs on
the displayed basis.
\end{proof}

\begin{proposition}\label{prop:geomfree}
Suppose $\varnothing\ne H\subseteq S$ and each $s\in H$
has weight $E$ and infinite exponent with every other
letter of $S$. Put $R=S\setminus H$ and
\[
      U=\{u\in W_R:m_X(u)\le E\},\qquad
      V=\{u\in W_R:m_X(u)<E\},\qquad
      e=\sum_{s\in H}t_s .
\]
Let $Q$ be the quiver with vertices $H$ and one arrow
$s\xrightarrow{u}t$ for each $s,t\in H$ and $u\in U$,
omitting $u=1$ when $s=t$. Reverse an arrow by interchanging
its ends and inverting its label. Then
\[
              eJ[E]e\simeq\Z Q .
\]
Here $\Z Q$ is the free abelian group on directed paths,
including length-zero paths, with multiplication by
concatenation in the order written and zero for
incompatible endpoints. If $D_E=H$, then
\[
              J[E]\simeq
                  \operatorname{Mat}^{\mathrm{fin}}_{V}(\Z Q),
\]
where the superscript requires finite support. In this
case the product of two leading basis elements in the
corner is zero for incompatible endpoints. Otherwise it
is the sum of the basis elements obtained by concatenation
after cancelling any number of opposite arrows at the
junction, including zero cancellations.
\end{proposition}
\begin{proof}
Here $W$ is the free product of $W_R$ with the
order-two groups on the letters of $H$. For positive
integral weights, the rule of cancelling inverse
syllables and then multiplying in one factor occurs
in \cite[round~16, \texttt{free\_product\_closure.md},
\S5]{TangNotes}. We give the calculation in the
present ordered convention to identify the quiver basis
and spell out the corresponding term when $W_R$ also
attains $E$.
Compare the equal-parameter subregular factorization in \cite[arXiv~v4, Theorem~1.4]{XuSub} and the
quiver presentation in \cite[Theorem~3.6]{DPWX}.
Here the labels of arrows may be arbitrary elements
of a parabolic subject to the displayed value bound.

Send a trivial path to $t_s$ at its vertex $s$ and
the arrow $s\xrightarrow{u}t$ to $t_{sut}$.
These elements belong to the indicated corners since
$n_s=1$ and $sut$ has value $E$. Indeed no braid
involves a letter of $H$, so the maximum of a word
containing such a letter is the maximum of $E$ and
the values of its intervening and exterior $R$-words.
Thus paths are in bijection with the indices of the
corner basis via
\[
       s_0\xrightarrow{u_1}s_1
       \xrightarrow{u_2}\cdots\xrightarrow{u_k}s_k
          \ \longmapsto\ s_0 u_1 s_1\cdots u_k s_k .
\]
Uniqueness uses the word property and records each
$u_j$ as an element of $W_R$.

We compute in the leading basis, allowing $D_E$ to
contain other elements. Trivial paths act by the
selectors. Take nontrivial paths with matching endpoints
and write their indices as
\[
  x=x'\cdot u\cdot s,\qquad y=s\cdot v_0\cdot y',
  \qquad u,v_0\in U ,
\]
where $x'$ ends and $y'$ begins in $H$. Put
$w=x'\cdot u\cdot s\cdot v_0\cdot y'$. We claim
\begin{equation}\label{eq:geomfreeprod}
 t_x t_y=t_w+\delta_{u,v_0^{-1}}\,t_{x'}t_{y'}
       +\sum_{\substack{z\in W_R\\m_X(z)=E}}
                 \gamma_{u,v_0,z^{-1}}t_{x' z y'} .
\end{equation}

Use the quotient by the canonical ideal of values above
$E$, with standard images $\mathsf T_z$. The surviving
standard images form a basis, and discarded standard
indices have strictly negative degree by triangular
elimination. Thus products of two standard images have
degree at most $E$ in this basis, and the degree-$E$
table on surviving inputs is the leading table, extended
by zero off the level, by {\rm(H2)} and triangularity.
Write
\[
     \mathsf T_u\mathsf T_{v_0}=\sum_{z\in U}a_z\mathsf T_z .
\]
Only parabolic indices occur by the subword property.
We have $\deg(a_1-\delta_{u,v_0^{-1}})<0$, the ordered
analogue of \cite[Lemma~3.6, (3.15)]{XieComplete}. Indeed the
difference $T_uT_{v_0}-\sum_{z\in U}a_zT_z$ is supported
in canonical coordinates on discarded indices $r$.
At each such index its coefficient has degree strictly
less than $\ba_X(r)$. For the first term this follows
from {\rm(H2)} and negative triangularity, since neither
input has value $\ba_X(r)$. For the sum use $\deg a_z
\le E<\ba_X(r)$. Taking the standard trace and applying
P1 proves the assertion.

The quadratic relation gives
\[
  \mathsf T_x\mathsf T_y=(v^E-v^{-E})\mathsf T_w
       +\sum_{z\in U}a_z\mathsf T_{x'}\mathsf T_z\mathsf T_{y'} .
\]
For $z\ne1$ the last product is reduced of value $E$,
since a nonempty $R$-word separates the two letters of
$H$. Taking degree $E$ gives~\eqref{eq:geomfreeprod}.
Only the first term reaches length $\ell(w)$, by the
length bounds on the two other products. Give a path the Coxeter length of its indicated index.
There are finitely many paths of each bounded length.
Multiplication by a final arrow increases the leading
length by the length of its label plus one, and the
remaining terms have smaller length. Induction therefore
makes the path images unitriangular, giving the first
isomorphism. Reversing paths and their
arrows corresponds to $*$.

Finally $B_s=V$ for every $s\in H$, since a proper
prefix before this final $s$ must have value below $E$.
If $D_E=H$, grouping the entries of
Corollary~\ref{cor:geomblocks} by their common indices
in $V$ proves the matrix formula. In this case $W_R$
has no element of value $E$, so the sum in
\eqref{eq:geomfreeprod} vanishes. The middle term can
contribute only if the labels are inverses and the two
shorter paths have matching endpoints. This is exactly
the cancellation of opposite arrows. Iteration gives
the stated multiplication.
\end{proof}

\begin{example}\label{ex:geomfree}
Take $W=W_{\{r,t\}}*\langle s\rangle$ with $m_{rt}=3$
and $X(r)=X(t)=1$. The values in $W_{\{r,t\}}$ are
$0,1,3$. For $X(s)=2$ the level $2$ therefore has
\[
     J[2]\simeq\operatorname{Mat}_5
                 \big(\Z\langle x_1,x_2,x_3,x_4\rangle\big) .
\]
The four loops have labels $r,t,rt,tr$. For example,
\[
       t_{srt s}\, t_{str s}=t_{srtstrs}+t_s .
\]
At $X(s)=4$
the longest element $rtr$ gives a fifth loop and the
matrix size becomes six. In each case the angle brackets
denote the free associative algebra.
\end{example}

\subsection{Restriction of arrangements}\label{sub:restrictarr}

There is a pointwise restriction for one-sided generation.
It does not require that any cell stay in the parabolic.
For $X\ge0$ let $\mathscr Y_X$ consist of the strictly
positive ordered weights $Y$ injective on $\Lambda$
and admitting a weak specialization $Y\to X$. Put
\[
   {\equiv_\bullet^X}=
   \operatorname{tr}^X_\bullet\ \vee\
      \bigvee_{Y\in\mathscr Y_X}{\sim_\bullet^Y},
\]
where the translations use $W_I$ for $I=\{s:X(s)=0\}$.
We call $\sim_\bullet^X\ \subseteq\ \equiv_\bullet^X$
generation at $X$. This definition requires no arrangement.
If a finite complete arrangement gives constant partitions,
this join is precisely the chamber join in~\eqref{eq:join}.
Indeed we can add all sign images of the arrangement.
Subdivision does not change the join, since every incident
chamber has an incident subchamber at the given point.
After changing signs on zero coordinates it suffices to
take positive chambers. Every injective refinement lies
in such a chamber, and conversely one can follow $X$ by
an injective point of any such chamber in lexicographic
order. For ordered $X$ the same argument uses the signs
of the finitely many defining forms.

\begin{proposition}[Restriction of the one-sided join]\label{prop:joinrest}
For any $K\subseteq S$, the restriction of
$\equiv_R^X$ to $W_K$ is the join of right translations
by $W_{K\cap I}$ and the right cell relations at the
weights $Y|_K$ for $Y\in\mathscr Y_X$. The parabolic
prefix map takes related elements to related elements
for these joins. Use the suffix map for left cells.

If no simple conjugacy class splits on restriction to
$K$, the resulting join is exactly $\equiv_R^{X|_K}$
in $W_K$. Under this no-splitting hypothesis, failure of one-sided
generation at a weight of $W_K$ implies failure at
\emph{every} nonnegative extension. The analogous assertion
holds for failure of refinement under the same hypothesis.
\end{proposition}
\begin{proof}
At a fixed weight, parabolic prefixes preserve right
comparisons by Section~\ref{sub:parind}. For $x=bq$
with $b\in W_K$, $q^{-1}\in W^K$, the parabolic prefix
of $xi$ for $i\in I$ is either $b$ or $bj$, where
$q i=j q$ for $j\in K$. In the latter case conjugacy
gives $j\in I$. Project each step of a path. Conversely each intrinsic equivalence at a restricted
weight lifts to its ambient cell by Section~\ref{sub:parind}.
Each translation by a generator in $K\cap I$ is available
in $W$ as well. This gives the reverse inclusion.

Under the additional assumption the simple class
lattice of $K$ is a coordinate sublattice. Every
injective positive refinement $U$ of $X|_K$ extends to
one of $X$. For the second component after $X$, use
$U$ on the represented classes and zero elsewhere,
and for the last component use a positive functional
injective on the lattice of the remaining classes.
The restriction is equivalent to $U$. This proves
the equality of joins. The last assertions use
restriction also for $X$ itself.
\end{proof}

\subsection{Products of two longest elements}\label{sub:pairlevels}

Xi compared dihedral longest elements in complete graphs
\cite[Corollary~4.4]{XiComplete}. Xie used the longest
element of a parabolic coset to join factors of the same
value \cite[proof of Theorem~8.2]{XieComplete}. For an
overlap of two finite pairs in rank three see
\cite[Lemma~9.5 and the proof of Theorem~9.6]{GaoXie}.
The following formula allows different values and
identifies the contribution from commuting letters.

\begin{corollary}[Two longest factors and the equal-parameter order]\label{cor:pairlevels}
Suppose that every spherical subset has size at most two.
Let $A,B$ be spherical, $I=A\cap B$ and $h=w_Aw_Iw_B$.
For every nonnegative ordered weight $X$ put
\[
 E_X(A,B)=\{X(i)+X(j): i\in A\setminus I,\ j\in B\setminus I,\
                                      m_{ij}=2\}.
\]
Then
\[
 \ba_X(h)=\max\bigl(\{X(w_A),X(w_B)\}\cup E_X(A,B)\bigr).
\]
If $W$ is irreducible and $X(s)=1$ for every $s\in S$, then
\[
 x\leq_{LR}y\quad\Longleftrightarrow\quad
                     \ba_X(x)\ge\ba_X(y).
\]
In particular, both assertions of
\cite[Conjecture~3.1]{BGS} hold for hyperbolic polygon groups.
\end{corollary}
\begin{proof}
The right descents of $w_Aw_I$ form $A\setminus I$.
Indeed for $i\in A$ the length of $w_Aw_I i$ is
$\ell(w_A)-\ell(w_I i)$, and a descent lies in the support.
Similarly the left descents of $w_Iw_B$ form $B\setminus I$.
Parabolic factorization gives
\[
             h=(w_Aw_I)\cdot w_B=w_A\cdot(w_Iw_B).
\]
Thus both longest elements occur. We can end $w_A$ in any
$i\in A\setminus I$ and start $w_Iw_B$ with any $j\in B\setminus I$.
If they commute, $ij$ is a longest factor as well.
This gives the lower bound by Theorem~\ref{th:twod}.

Now take such $i,j$ with $m_{ij}\ne2$. Every $i$ precedes
every $j$ in the first factorization. A braid move involving
at most one of these letters preserves this order. A braid
move involving both would already require a $j$ before
an $i$. By the word property no reduced expression of $h$
contains an alternating factor in $i,j$ of length at least
three. If $m_{ij}=\infty$ there is no finite dihedral
contribution. Otherwise every mark in Section~\ref{sub:markers}
using both letters has length at least three and is excluded.
Every other contributing factor is supported in
$A$ or $B$, or is a commuting pair counted in $E_X(A,B)$.
Within a spherical set the longest value bounds all the
forms, since
$kX(s)-(k-1)X(t)\le k(X(s)+X(t))$ for $m_{st}=2k$.
Theorem~\ref{th:twod} gives the upper bound.

At unit weights the value of any element is the maximum
length of a spherical longest factor. An element precedes
each of its factors in the two-sided preorder by length
addition. By {\rm(H1)} it is equivalent to every attaining
factor, and the preorder can only increase the value on
passing to a predecessor. The one-sided equalities at equal
value below use P9 and P10, also included in {\rm(H1)}.
To prove the converse take
$m=\ell(w_A)\ge\ell(w_B)$, first with $m\ge2$. Each member
of $E_X(A,B)$ is $2$, so $\ba_X(h)=m$ and
\[
                  w_A\sim_R h\leq_L w_B .
\]
For distinct noncommuting $s,t$ the word $st$ has value
one, giving $s\sim_R st\sim_L t$. Irreducibility connects
all simple reflections by such pairs. The identity is
alone at value zero and every element precedes it.
This proves the assertion for all values.

For a hyperbolic polygon there is no spherical triple.
For three sides this follows from the angle sum, and with
more sides each triple contains nonconsecutive sides.
The noncommuting graph is connected. For at least five
sides the nonconsecutive pairs alone connect it. A hyperbolic
quadrilateral has an angle less than $\pi/2$, and a hyperbolic
triangle has at most one right angle. By the word property
a nonidentity element has value one precisely when its
reduced expression is unique. This is Lusztig's description
of the subregular cell \cite[\S3.8]{LusSub}, also stated
in \cite[arXiv~v4, Proposition~3.6 and Corollary~3.1]{XuSub}. For each finite exponent
$e_i$, the set $C_i$ of Section~\ref{sub:markers} is exactly
the level of value $e_i$. This proves both assertions,
including the case with ideal vertices.
\end{proof}

For example, take $A=\{s,t\}$ and $B=\{u,v\}$ with
$m_{st}=m_{uv}=m_{su}=2$ and all other off-diagonal
exponents infinite. At weights $(3,1,3,1)$ in the order
$s,t,u,v$, both longest elements have value four, but
$h=tsuv$ has value six because of $su$. When both
pairs have exponent at least three, twice
the weight of each letter is at most the weight of its
own longest element. The additional sums then never
exceed the larger of the two longest values.

\section{Commuting pairs with no common finite neighbour}\label{sec:cut}

Theorem~\ref{th:twod} already determines the positive
cells. For the following diagrams we establish the three
standard-basis conditions of Xie's induction directly.
This also gives a separate route to the positive result
for the reflection systems in Section~\ref{sec:complete}.
Assume
\begin{equation}\label{eq:separate}
 m_{st}=2,\quad u\notin\{s,t\}
        \quad\Longrightarrow\quad
              m_{su}=\infty\ \text{or}\ m_{tu}=\infty .
\end{equation}
Every finite standard parabolic has rank at most two, by
the rank-three finite Coxeter diagrams. Moreover, if three
distinct letters have pairwise finite exponents, all three
exponents are at least three. This will allow us to keep
the dihedral estimates in Section~\ref{sub:crit}.

\begin{theorem}\label{th:separate}
For systems satisfying~\eqref{eq:separate} and positive
integral weights, conditions {\rm(i)--(iii)} of
Section~\ref{sub:crit} hold at each step of the decreasing
induction, also on all standard parabolics. In particular,
Lusztig's P1--P15 hold. The factor formula
\eqref{eq:factors} and the right cell and prefix descriptions
of Proposition~\ref{prop:factor} hold, also for positive
ordered weights. In particular the positive conclusions of
Theorem~\ref{th:positive} apply to these systems.
\end{theorem}

\subsection{The first decrease in length}\label{sub:decrease}

We adapt the length arguments of \cite[Lemmas~2.2--2.5]{XiComplete}
and \cite[Lemmas~5.2--5.3]{XieComplete}. The restriction to
a \emph{finite} pair in the first statement below is important.

\begin{lemma}\label{lem:pair}
If $x\cdot s\cdot t$ is reduced and $m_{st}<\infty$ with
$s\ne t$, then $\mathcal R(xst)\subseteq\{s,t\}$.
\end{lemma}
\begin{proof}
For $m_{st}=2$ both letters are descents, leaving no room
for a third. Suppose $m_{st}\ge3$ and there is a further
descent $u$. Then $m_{ut}<\infty$, and removing the final
$t$ from the longest suffix on $\{u,t\}$ shows that $u$
is a descent of $xs$. Thus $m_{us}<\infty$. All three
exponents are at least three by~\eqref{eq:separate}.
This contradicts \cite[Lemma~2.2]{XiComplete}, whose
hypothesis concerns just these three letters. Equivalently
one can induct on length, since $xs$ now has a suffix
$tu$ and a descent $s$.
\end{proof}

\begin{lemma}\label{lem:first}
If $xy$ is not length-additive and
$\mathcal R(x)\cap\mathcal L(y)=\varnothing$, there is a
finite pair $K$ such that the longest suffix of $x$ and
the longest prefix of $y$ in $W_K$ have lengths at least
two, strictly less than $m_K$, and with sum greater than
$m_K$. Here $m_{\{s,t\}}=m_{st}$. The opposite letters
at the junction are distinct.
\end{lemma}
\begin{proof}
Choose a reduced expression $t_1\ldots t_n$ of $y$ for
which the first decrease of length on appending the letters
to $x$ occurs as early as possible, say at $t_j$. Then
$j\ge2$. Both $t_{j-1},t_j$ are descents just before the
decrease. Put $K=\{t_{j-1},t_j\}$ and $m=m_K$, which is
finite. Let $h$ be the number of consecutive letters from
$K$ at the end of $t_1\ldots t_{j-1}$. Then $1\le h<m$.
Before these $h$ letters, the current element has a
parabolic suffix of length $m-h$, since it is obtained by
stripping them from the longest suffix $w_K$.

If $m-h\ge2$, Lemma~\ref{lem:pair} excludes any last letter
outside $K$ at this earlier stage. Thus $h=j-1$. If
$m-h=1$, the last $h$ letters followed by $t_j$ form
$w_K$. Its other expression starts with the descent just
identified and would give an earlier decrease. This is
impossible. Hence $y$ has a prefix of length $j$ in $W_K$
and $x$ a suffix of length $m-j+1\ge2$. Neither can contain
$w_K$, by the disjointness of the two descent sets.
\end{proof}

\begin{lemma}\label{lem:middle}
Let $K=\{s,t\}$ be finite, with
$(\mathcal R(x)\cup\mathcal L(y))\cap K=\varnothing$.
Let $v\in W_K$ have length at least two.
\begin{enumerate}
\item If $\ell(v)\ge3$ or $v=w_K$, then
$xvy=x\cdot v\cdot y$.
\item If $v=st$ and $xsty$ is not length-additive, then
for some $r\notin K$,
\[
 \mathcal R(xs)=\{s,r\},\qquad \mathcal L(ty)=\{t,r\},
 \qquad \deg(T_{xs}T_{ty})\le L(r).
\]
All exponents on $\{s,t,r\}$ are finite and at least three.
\end{enumerate}
\end{lemma}
\begin{proof}
The last two letters of $xv$ give
$\mathcal R(xv)\subseteq K$. If there is a decrease on
appending $y$, Lemma~\ref{lem:first} gives a suffix of
$xv$ ending in $pq$ for a finite pair, with $q\in K$ and
$p\in\mathcal L(y)$ outside $K$. If $v=w_K$, this
contradicts Lemma~\ref{lem:pair} for $pq$, since both
letters of $K$ are descents. Otherwise $q$ is the last
letter of $v$, and $\ell(v)\ge3$ would give
$p\in\mathcal R(xvq)\subseteq K$ by Lemma~\ref{lem:pair}.
This proves the first assertion.

For $v=st\ne w_K$ we obtain $\mathcal R(xs)=\{s,p\}$,
and similarly $\mathcal L(ty)=\{t,p'\}$ for $p'\notin K$.
If $p\ne p'$, apply the first assertion at the longest
prefix on $\{t,p'\}$ of $ty$, with left factor $xs$.
This gives additivity, a contradiction. Write $p=p'=r$.
Condition~\eqref{eq:separate} gives the assertion on the
exponents.

Put $a=xsr$, $b=rty$ and $\xi_r=v^{L(r)}-v^{-L(r)}$,
using $v$ here as the Hecke parameter. Then
\[
              T_{xs}T_{ty}=\xi_r T_aT_{ty}+T_aT_b .
\]
Here $\mathcal R(a)=\{s\}$ and $\mathcal L(b)=\{t\}$,
by deleting a letter from the respective longest words
and using Lemma~\ref{lem:pair}. The first product on
the right is length-additive by part (1) at the longest
prefix on $\{t,r\}$. If either $m_{sr}$ or $m_{tr}$
exceeds three, the second product is length-additive by
part (1) applied to the corresponding remaining word of
length at least three, from the appropriate side.

If both are three, then $L(s)=L(t)=L(r)$.
Write $ty=w_{\{t,r\}}\cdot y'$, so $b=tr\cdot y'$.
If $ab$ is not length-additive, apply part (2) by induction
on total length with middle word $tr$ and outside
factors $a,y'$. The extra descent in $\mathcal R(at)$
must be $s$ by Lemma~\ref{lem:pair} at the suffix $st$.
The degree bound is therefore $L(s)=L(r)$, which proves
the assertion.
\end{proof}

\subsection{The degree criterion}\label{sub:degreeproof}

\begin{proof}[Proof of Theorem~\ref{th:separate}]
Use the notation and induction hypotheses of
Section~\ref{sub:crit}. We verify (i)--(iii). In the
noncommuting case the degree argument follows
\cite[Propositions~6.3, 6.6]{XieComplete}. We give the
details to locate where commuting pairs are allowed.

\smallskip
\noindent\emph{Equality in the degree bound.}
By inversion it suffices to show that equality forces
$y\in\Omega_N$. We may take $x,y\in\Omega_{\le N}$
and induct on $\ell(y)$. The assertion for $y=1$ follows
from $\deg\mathsf T_x\le0$. If $r\in\mathcal L(y)$ is an ascent of $x$, replace the
inputs by $xr,ry$. A removed first input gives strict
inequality by Section~\ref{sub:crit}. Otherwise induction
applies, and $f(ry)=N$ forces $f(y)=N$ by factor inclusion. Otherwise take $r\in\mathcal L(y)$, so
$r\in\mathcal R(x)$. If $x\cdot(ry)$ is reduced, use
\[
    \mathsf T_x\mathsf T_y
      =\mathsf T_{xr}\mathsf T_{ry}+\xi_r\mathsf T_{xry}.
\]
The first term is handled by induction, and the second has
degree at most $L(r)\le f(y)\le N$.

If $x(ry)$ is not length-additive, there is a finite pair
$K$ such that $y$ has a prefix in $W_K$ of length at least
two. Indeed a common descent of $x$ and $ry$ on the
respective sides gives such a pair with $r$. Otherwise
Lemma~\ref{lem:first} supplies a finite pair, and
Lemma~\ref{lem:pair} applied to its suffix of $x$ shows
that $r$ belongs to the same pair. Write the parabolic
factorizations $x=x_0\cdot u$ and $y=v_0\cdot y_0$ with
$u,v_0\in W_K$, $\ell(v_0)\ge2$. Both parabolic inputs
survive, by the factor definition. Expand
\begin{equation}\label{eq:parprod}
 \mathsf T_x\mathsf T_y
      =\sum_{z\in W_K,\ f(z)\le N}
                     c_z\mathsf T_{x_0z}\mathsf T_{y_0}.
\end{equation}
If $K$ commutes then $v_0=w_K$ and the whole finite
algebra survives. In this case the bounds on $c_1,c_s,c_t$
and the degree-$N$ test of Section~\ref{sub:crit} follow
immediately by multiplying the two rank-one formulas.
For example the coefficient at a singleton $s$ has degree
$L(s)$ only if $s$ occurs in both inputs.

For $z=1$ apply induction to $y_0$. For a letter $z=p$ use
\begin{equation}\label{eq:singleterm}
 \xi_p\mathsf T_{x_0p}\mathsf T_{y_0}
 =\mathsf T_{x_0p}\mathsf T_{py_0}
                   -\mathsf T_{x_0}\mathsf T_{y_0}.
\end{equation}
Both products on the right have degree at most $N$.
Equality for the summand of~\eqref{eq:parprod} thus requires
$\deg c_p=L(p)$, so $v_0p<v_0$. By induction $y_0$ or
$py_0$ has value $N$. Both are suffixes of $y$, as required.
For $\ell(z)\ge2$ and $x_0zy_0$ length-additive, use the
finite test for $\deg c_z=N$.

There remains only $z=st$ as in Lemma~\ref{lem:middle}(2),
with $K=\{s,t\}$. The standard degree bound $L(r)$ in that
lemma passes to the quotient, since each standard image
has degree at most zero. For $\deg c_{st}\le0$ use the
occurrence of $r$ in $y_0$. For the positive possibilities
use the bounds for $c_{st}$ in Section~\ref{sub:crit}.
If the bound is $L(s)$ with $su<u$, then $x$ contains
$w_{\{s,r\}}$, so $L(s)+L(r)<L(w_{\{s,r\}})\le N$.
The case $L(t)$ with $v_0t<v_0$ is symmetric.
For $|L(s)-L(t)|$ apply the corresponding strict inequality
to the heavier letter, which starts and ends the active
alternating word. It remains to consider $u=v_0=w_K$.
All three dihedral longest weights are at most $N$, since
the corresponding words are factors of $x$ or $y$. Hence
\[
 2L(s)+L(t)\le N,\qquad 2L(t)+L(r)\le N,\qquad
 2L(r)+L(s)\le N.
\]
These follow by taking alternating words of length three.
Their sum gives $L(s)+L(t)+L(r)\le N$. Equality forces
each longest word to have length three and weight $N$.
In particular $f(y)=N$. This proves (i).

\smallskip
\noindent\emph{Length additivity.}
For a nonsimple $d\ne1$ in $D_N$, the hypotheses
$x\in U_d^{-1}, y\in U_d$ imply that $x,y$ are shortest
on the respective sides for its supporting pair. For
the active word of length $m_{st}-1$ the missing descent
would complete a longer word of strictly larger value.
Thus Lemma~\ref{lem:middle}(1) applies. For $d=s$ simple,
$\mathcal R(bs)=\mathcal L(sy)=\{s\}$ with $b\in B_s$,
since a second descent would give a longest word of
value greater than $N=L(s)$. If $bsy$ is not reduced, apply
Lemma~\ref{lem:first} to $bs,y$. Its pair is $\{s,t\}$,
say. As $f(b)<L(s)$, the alternating suffix of $bs$ can
have length only two and $L(t)<L(s)$. Thus $m_{st}$ is
even and the prefix of $y$ in the pair has length at least
$m_{st}-1$. The word $sy$ contains the active alternating
word starting with $s$, of value strictly above $N$.
This is impossible. The identity case is immediate.

\smallskip
\noindent\emph{Lower coefficients.}
For $u=1$ use $-\deg p_{1,d}=N$ and (i), with $f(x)<N$
if $x\in B_d$ and $d\ne1$. For $u=p$ simple,
\eqref{eq:singleterm} with $x,y$ in place of $x_0,y_0$
gives the bound $N-L(p)$. If $p$ is a left descent of
$d$, this is $-\deg p_{p,d}$. In this descent case, for
$x\in B_d$ and $p<d$, both $x$ and $xp$ have smaller
value, giving strictness by (i). If $p$ is not a left
descent of $d$, it is the light letter of the active
alternating word, and $-\deg p_{p,d}=N+L(p)$.

For $\ell(u)\ge2$ a length-additive product has degree
at most zero, which suffices. The only exception is
$u=st$ with the configuration of Lemma~\ref{lem:middle}(2).
If $d=w_K$, then $w_{\{s,r\}}$ occurs in $xs$ and
$w_{\{t,r\}}$ in $ty$. The same three inequalities as above
give $L(r)\le N-L(s)-L(t)$. For $x\in B_d$ the inequality
from $xs$ is strict, since $xs$ is a proper prefix of
$xd$. If $d$ is the active alternating word, the heavier
letter $p$ is either $s$ or $t$, and $w_{\{p,r\}}$
occurs in $xd$ or $dy$. Hence $L(r)+L(p)<N$, which
gives the strict bound $L(r)<N-L'(u)$.

All three conditions hold on every standard parabolic,
since~\eqref{eq:separate} is inherited. The criterion
finishes the proof at integral weights. The extension in
Section~\ref{sub:markers} and the proof by descent sets
in Section~\ref{sub:short} use just the resulting positive
description and the rank bound on finite parabolics.
\end{proof}

\begin{example}\label{ex:square}
Take a square with consecutive exponents $2,5,3,6$ and
with both diagonals infinite. Each commuting pair has
disjoint finite neighbourhoods outside the pair.
Theorem~\ref{th:separate} applies to the whole group,
although its graph is neither complete nor right-angled.
\end{example}

\section{A diagram criterion on coordinate faces}\label{sec:complete}

We continue under~\eqref{eq:separate}. In particular every
complete graph is allowed. Compare all forms of
Section~\ref{sub:markers} and take the coordinate hyperplanes
and sign images.

\begin{theorem}\label{th:complete}
For any finite-rank system satisfying~\eqref{eq:separate}
the indicated arrangement has constant partitions on facets,
refinement under incidence and the finite integral filtrations
of \cite[Theorem~6.3]{SeriesIV}. Two-sided generation~\eqref{eq:join}
holds on every face. For complete graphs the two-sided cells
are exactly the levels at all weights.

For the one-sided assertions fix a zero set $I$ and write
$J_+=S\setminus I$. Consider the following configuration
\begin{equation}\label{eq:obstruction}
 \begin{gathered}
   i\in I,\quad s,p,q\in J_+,\quad p\ne q,\qquad
   \bar p=\bar q=\bar s,\\
                    m_{si}=2k,\qquad m_{pq}=k,\qquad k\ge2 .
 \end{gathered}
\end{equation}
Here $s$ may equal $p$ or $q$. If no such configuration
occurs, both one-sided generation formulas hold at every
weight with zero set $I$. If one occurs, the formulas fail
at \emph{every} weight with zero set $I$, for every
finite complete arrangement satisfying part~{\rm(a)}.
Thus Conjecture~A for the whole system is equivalent to
the absence of~\eqref{eq:obstruction} for every union $I$
of weight classes. Whenever A holds, B holds also for the
essential arrangement.
\end{theorem}

\subsection{The positive system on a coordinate face}
\label{sub:tildecomplete}

\begin{lemma}\label{lem:stable}
Condition~\eqref{eq:separate} is inherited by the positive
system of Section~\ref{sub:zero}.
\end{lemma}
\begin{proof}
For $s\in J_+$ put $H_s=W_{I\cap s^\perp}$.
Write $s_g=gsg^{-1}$, indexed by $gH_s$ in $G=W_I$.
Two generators over different letters have finite exponent
only if their cosets meet and their underlying letters
have finite exponent. Two distinct generators over $s$
have finite exponent only if, after simultaneous conjugation
by $G$, they are $s_1,s_i$ with $i\in I$ and
$4\le m_{si}<\infty$, and then their exponent is $m_{si}/2$.
This is the matrix rule of Section~\ref{sub:zero}.

A commuting pair above distinct letters may be written
$s_1,t_1$. A common finite neighbour over a third letter
is excluded by~\eqref{eq:separate} downstairs. A neighbour
over $s$ would require $i\in H_s H_t H_s$ with
$4\le m_{si}<\infty$. This implies $m_{it}=2$ by the
support property for parabolics, again impossible. The case
over $t$ is symmetric.

For a commuting pair $s_1,s_i$ we have $m_{si}=4$.
A common neighbour over $t\ne s$ would require $m_{st}<\infty$
and $i\in H_s H_t H_s$, with the same contradiction.
For a neighbour over $s$, put
$D=\{j\in I:4\le m_{sj}<\infty\}$. Each exponent between
$D$ and $I\cap s^\perp$ is infinite by~\eqref{eq:separate}.
On the parabolic generated by these sets there is therefore
a homomorphism to $\Z/2$ sending $D$ to one and $H_s$ to
zero. The three pairwise finite adjacencies over $s$ would
give a triangle of cosets, each step changing this parity.
This is impossible.
\end{proof}

Theorem~\ref{th:separate} now applies to the system on
every finite subset of $\widetilde S$. Apply
\cite[Proposition~3.4]{SeriesII}. The formulas for
factors, values and shortest prefixes pass to the union.
Indeed the factors of any fixed word belong to the parabolic
on its letters. Values and detected distinguished elements
are unchanged on enlarging the finite set, and witnesses for
a cell comparison use only finitely many letters. The finite
exponents in $\widetilde S$ have a common bound and there
are only finitely many simple weights, so the integral
values are bounded on the union. This proves the
integral hypothesis on every zero set by~\eqref{eq:zero}.

Projecting~\eqref{eq:factors} from a positive lift gives
the same maximum formula at $X$, allowing zero weights
and including both orientations of the alternating words.
In particular (H4) holds at all nonnegative integral
weights. We may use \cite[Corollary~5.6]{SeriesIII} and
\cite[Theorem~6.3]{SeriesIV}. The essential arrangement
when A holds is covered by \cite[Corollary~6.4]{SeriesIV}.

\subsection{Shortest prefixes on a coordinate face}\label{sub:noconfig}

Write $w=\pi(w)g$ with $\pi(w)\in\widetilde W$, $g\in G$.
In a reduced expression for $w$ the word for $\pi(w)$
is obtained by keeping the letters outside $I$, each conjugated
by the product of the preceding letters in $I$.
In particular a prefix projects to a prefix.
Write $x\wedge y$ for the greatest common prefix in
the right weak order, as in Section~\ref{sub:weight}.

\begin{lemma}\label{lem:liftprefix}
Suppose the integral hypothesis holds on the given
zero set and the positive system has the shortest-prefix
description of right cells in Proposition~\ref{prop:factor}.
Suppose also that~\eqref{eq:factors} with both
orientations allowed gives the values at $X\ge0$,
with every finite standard parabolic of rank at most two.
Then a right $X$-cell $\widetilde D G$ has a unique
shortest member $a$. It is the shortest representative
in $hG$, where $h$ is shortest in $\widetilde D$.
The cell consists of all extensions of $a$ at its
value. In particular
\begin{equation}\label{eq:weakmeetcell}
 x\sim_R^X y\quad\Longleftrightarrow\quad
 \ba_X(x)=\ba_X(x\wedge y)=\ba_X(y).
\end{equation}
\end{lemma}
\begin{proof}
We may take a cell of positive value. There is an
attaining factor $d$ of $a$ such that deleting any
nonempty set of zero letters from it leaves a
nonreduced word. To see this, factors using positive
letters alone already have the property. In a mixed
commuting pair take the positive singleton. In a
mixed pair with $X(s)>0=X(i)$ and $m_{si}=2k\ge4$,
the only additional value needed is $kX(s)$ and
one may take
\[
                     d=[s,i]_{2k-1}.
\]
The full longest word contains this factor as well.
Deleting any of its zero letters puts two copies of
$s$ together. This proves the assertion.

The prefix of $a$ through $d$ already has the full
value. Its projection is a prefix of $h$ of that
value, so equals $h$. The remaining letters must
then be in $I$. As $a$ has no right descent in $I$,
it ends in $d$.

Let $z\in\widetilde D G$. In $a(a^{-1}z)$ the numbers
of letters outside $I$ add, because $h$ is a prefix
of $\pi(z)$. Apply deletion to the concatenation of
reduced expressions, using the suffix $d$ just found.
Only zero letters can be deleted. The surviving part
of $a$ still ends in $d$, since the final expression
is reduced. Its projection is a prefix of $\pi(z)$
of the value and length of $h$. It must be $h$,
by the description in the positive system and
the prefix comparison at equal value. Minimality
in the coset now excludes any deletion from $a$.
Thus $a$ is a prefix of $z$. Conversely any extension
of $a$ of the same value lies in its right cell by
{\rm(H1)}. At value zero the cell is $G$, with
shortest member $1$. Taking the greatest common prefix
gives~\eqref{eq:weakmeetcell} by monotonicity.
\end{proof}

\begin{example}\label{ex:meetshort}
In the dihedral group with $m_{si}=4$, $X(i)=0<X(s)$,
the two elements $si$ and $is$ have the same value
but have greatest common prefix $1$. They are in
different right cells. The words $sis$ and $sisi$
of twice this value have greatest common prefix $sis$,
as in \cite[Example~5.17]{SeriesII}. It matters that
one is taking the greatest common prefix of group
elements. The expression $isis$ for the second
element has a different first letter.
\end{example}

\subsection{Joining the two dihedral words}\label{sub:LRgen}

For nonnegative $X$ let $\approx$ denote the right-hand
join in~\eqref{eq:join} on the right side and let $\equiv$
denote its two-sided counterpart. Every positive lift
$(X,\eta)$ with $\eta(i)>0$ for $i\in I$ gives relations
contained in these joins, even when the lift lies on
further walls. Indeed the positive theorem expresses its
cells by its incident chambers, which are incident to $X$
as well. Subdivision by the sign images of the hyperplanes
does not change this assertion.

For~\eqref{eq:obstruction} put $K=\{p,q\}$ and take a
shortest path of finite odd edges from $s$ to $K$,
\[
                s=a_0,\ a_1,\ldots,a_j\in K .
\]
Here only the last vertex lies in $K$, and $j=0$ if
$s\in K$. All its letters have the same weight. Put
$P=a_0\cdots a_{j-1}$, with $P=1$ for $j=0$.
Let $d=[s,i]_{2k-1}$. The two useful words are
\begin{equation}\label{eq:path}
              u=w_K P^{-1},\qquad v=u[i,s]_{2k-2}.
\end{equation}

\begin{lemma}\label{lem:bridge}
For every configuration~\eqref{eq:obstruction} one has
$w_K\equiv d$.
\end{lemma}
\begin{proof}
Use the lift with secondary value zero on $J_+$ and one
on $I$. In $v$ the only braid is the one on $K$. Indeed
if $j>0$ the last vertex outside $K$ is joined by an odd
edge to one member of $K$ and cannot commute with the
other by~\eqref{eq:separate}. All internal path letters
are distinct. At the other end, the neighbour of $s$ on
the path cannot commute with $i$ for the same reason.
For $j=0$ the other member of $K$ cannot commute with $i$
either. These observations also show that neither
expression of $v$ admits a cancellation.

The value of $v$ in the lift is that of $w_K$. A possible
factor $d$ has smaller secondary value. The word $vi$
has a factor $w_{\{s,i\}}$ of strictly larger secondary
value, and this is its value. In fact the additional
braid on $\{s,i\}$ replaces the initial $s$ of that
block by $i$. For $j=0$ it leaves a preceding word
of length $k-1$ on $K$, ending in the other letter.
For $j>0$ the two braid blocks are disjoint. No alternating block of length at least three can
cross the new junction. The only possible new commutation
is when $j=1$ and $i$ commutes with the member of $K$
other than $a_1$. In that case swapping those two letters
puts the commuting pair between $a_1$ and $s$. Both
new outside adjacencies have exponent $\infty$ by
\eqref{eq:separate}, and the commuting pair itself has
smaller value. This accounts for all expressions by the word
property. By the prefix and suffix comparisons and the
allowed translations we get
\[
      w_K\equiv v\equiv vi\equiv w_{\{s,i\}}\equiv d .
\]
\end{proof}

\begin{proof}[Proof of the generation assertions]
We claim that $w$ is always $\equiv$-equivalent to
the shortest member of its right $X$-cell. In the absence
of~\eqref{eq:obstruction} we prove the same with $\approx$.
Use induction on length, applying
Lemma~\ref{lem:liftprefix}. Suppose $w$ is not shortest
in its right $X$-cell. Thus a proper prefix $w'$ has
the same value. A right descent in $I$ gives an immediate
shortening by translation. If $w$ has a shorter prefix
in its right cell in some incident positive chamber,
that prefix is in its right $X$-cell by refinement
and induction applies again.

We may therefore assume that all right descents have
positive weight at $X$ and $w$ is shortest in every
incident positive chamber. For each attaining factor
of $w'$ at $X$ let $F$ be its form, using a
singleton if the two weights in an alternating factor
tie at $X$. We apply the directions of
Section~\ref{sub:short} with $\eta(i)>0$ on $I$.

If $\mathcal R(w)=\{s\}$, every attaining chamber suffix
has a form in~\eqref{eq:candidates}. For $F$ from a
longest word of length at least two, take the all-ones
direction. For another heavy class, decrease $S_0$ and
use sufficiently small positive directions at the zero
letters. For $F=S_0$ raise all other coordinates. For
$F=kS_0-(k-1)U$ with $U(X)>0$, decrease $U$ and raise
the zero coordinates. When $U(X)=0$, fix $S_0$, take
$0<\eta(U)<1/k$ and use direction one at all other
coordinates except $S_0$. A tied candidate with a
different light coordinate decreases by at least one,
and a tied candidate with the same light coordinate has
the same $k$. In all cases $w'$ would still attain the
value of $w$ in an incident chamber, a contradiction.

If $\mathcal R(w)=K$ is a pair, its letters are positive
and the attaining chamber suffix is always $w_K$.
When the restriction of $F$ to the positive coordinates
differs from the form of $w_K$, first fix the zero
directions and then choose the remaining coordinates
to make $F$ strictly larger. If the two forms agree
before restriction, they are tied in every lift. These
possibilities are again excluded by minimality.
The only remaining form with the same restriction is
$kL(s)-(k-1)L(i)$ as in~\eqref{eq:obstruction}. Indeed
a mixed longest word gives $kL(s)+kL(i)$ and would
strictly exceed the value of $w_K$. A mixed commuting
pair restricts to a singleton.

Thus in the absence of the configuration the induction
is complete. In its presence choose an incident positive
chamber and there an attaining factor of $w'$. By the
previous argument it must be a word $d$ of
Lemma~\ref{lem:bridge}, since projection gives an
attaining factor at $X$. Now $w\equiv w_K\equiv d\equiv w'$.
The first and last relations use the equal-value factor
comparisons in this chamber. Apply induction to $w'$.
This proves the claim.

The claim and
inversion therefore give the two-sided generation assertion,
and both one-sided ones when there is no configuration.
\end{proof}

\begin{corollary}\label{cor:completelevels}
If the original graph is complete, each $X$-level is
a single two-sided cell.
\end{corollary}
\begin{proof}
Use signs to assume $X\ge0$. At value zero translations
connect the whole level $G$. Each word at value $e>0$
can be connected to an attaining factor in a positive
lift. A heavy-light factor on letters tied at $X$ can
in turn be connected to a singleton by a lift keeping
the tie. The remaining factors have forms which stay
active on every positive lift.

For two such factors of primary value $e$ whose forms
have different restrictions to $J_+$, prescribe positive
secondary values on $I$ and solve the single equality
for the free secondary coordinates on $J_+$. The two
factors are equivalent at this lift by
Proposition~\ref{prop:factor}. With identical restrictions,
two factors supported on $J_+$ remain tied on every lift.
For two factors involving $I$, pass to their longest
words by translation and choose equal secondary weights
on $I$. The remaining case of one factor of each kind
is Lemma~\ref{lem:bridge}. These comparisons in incident
lifts are contained in the face relation by refinement.
\end{proof}

\roomfor{7}

\subsection{The separating set in arbitrary rank}\label{sub:configuration}

\begin{proposition}[The exact region of separation]\label{prop:coneregion}
For a configuration~\eqref{eq:obstruction} take the path
and notation of~\eqref{eq:path}. Put
\[
             x=(si)^{k-1}P,\qquad w=x w_K,\qquad
             \mathcal P=\{w\cdot u:u\in W\},
\]
where the dot requires length additivity.
At an arbitrary nonnegative ordered weight $L$,
the set $\mathcal P$ is a union of right cells
if and only if
\begin{equation}\label{eq:conespan}
                        0<L(i)<kL(s).
\end{equation}
No restriction is imposed on the remaining classes.
\end{proposition}
\begin{proof}
Here $w=v^{-1}$ for the word in~\eqref{eq:path}.
In particular $d$ is a prefix, and there is only
the braid on $K$. If $L(s)=0$, removal of a final
letter in $K$ stays in the same right cell. If
$L(i)=0<L(s)$ the projected factor formula gives
$\ba_L(d)=\ba_L(w)=kL(s)$, so $d\sim_R^L w$.
In both cases the set fails the assertion.
If $L(i)\ge kL(s)>0$, the value of $w$ is $L(i)$.
Indeed the only full nonsingleton longest factor
is $w_K$, and the alternating factor starting with
$i$ of length $2k-1$ would require $k$ copies of
$i$. There are only $k-1$. The one starting with
$s$ cannot exceed $L(i)$ in this range. Thus $w$
is right equivalent to the shorter prefix $si$.

Assume~\eqref{eq:conespan}.
The last letter of $x$ is its only right
descent and lies outside $K$. By
Lemma~\ref{lem:middle}(1) the words in $\mathcal P$ are
exactly $wu$ for $u$ shortest in $W_Ku$. An exit by a
right letter $q'$ therefore gives $uq'=p_0u$ with
$p_0\in K$ and $\ell(p_0u)=\ell(u)+1$. In particular
$q'$ is conjugate to $s$ and cannot belong to $I$.

The following description controls every possible length
of $u$. While $u$ is nonempty, take an initial letter
$r_1$ of $u$. Then $p_0u$ has left descents $p_0,r_1$.
Put $m=m_{p_0r_1}<\infty$ and $A_1=[r_1,p_0]_{m-1}$.
The longest prefix gives
\[
    u=A_1\cdot u_1,\qquad p_0 A_1=A_1p_1,\qquad
      p_1u_1=u_1q',
\]
where $p_1=p_0$ for even $m$ and $p_1=r_1$ for odd $m$.
The last product is again an ascent. Iteration writes
$u=A_1\cdots A_j$ as a length-additive product of
alternating words, each one letter short of its longest
word. Each $p_h$ is conjugate to $s$. At a junction the
next letter differs from the last by reducedness, and
from $p_h$ by the ascent. The last and next letters are
both finite neighbours of $p_h$, so they do not commute.
If either adjacent block has length one, one of the two
neighbours commutes with $p_h$ and the junction has
exponent $\infty$. If both blocks have length at least
two, the penultimate letter of the first block and the
second letter of the next block are both $p_h$. Thus no
finite alternating block of length at least three crosses
the junction. This reasoning also applies at the first
junction with $w_Kp_0$, since $r_1\notin K$.
Consequently the displayed expression for $wp_0u$
admits no braid or cancellation.

Put $K_h=\{p_{h-1},r_h\}$. In the \emph{interior}
word $wu$ every $p_{h-1}A_h=w_{K_h}$ is a factor.
Indeed end $w$ in $p_0$ and successively move
$p_{l-1}$ through $A_l$ for $l<h$. In contrast
the exterior word $wp_0u$ has only the proper
blocks $A_h$ at these positions. We have
\[
        \ba_L(A_h)< L(w_{K_h}).
\]
For two positive weights use the dihedral formula.
When $L(r_h)=0$, the length-one block has value
zero. For $m_{p_{h-1}r_h}=2l\ge4$ the block begins
with $r_h$ and has value $L(s)<lL(s)$.

Also $\ba_L(wp_0)<kL(s)$. Its initial part
contains no nonsingleton longest word. The only
possible alternating contribution greater than
the singletons is bounded by
$kL(s)-(k-1)L(i)$, since all path letters have
the same weight and there are only $k-1$ copies
of $i$. Both singletons are strictly below $kL(s)$
by~\eqref{eq:conespan}. The junctions just examined
exclude any further contribution. Consequently
\[
\begin{aligned}
  \ba_L(wuq')&=\max\big(\{\ba_L(wp_0)\}
                              \cup\{\ba_L(A_h):1\le h\le j\}\big)\\
   &<\max\big(\{kL(s)\}
                              \cup\{L(w_{K_h}):1\le h\le j\}\big)
      \le\ba_L(wu).
\end{aligned}
\]
This works also with no blocks. Right cells are
connected by equal-value steps by
Lemma~\ref{lem:liftprefix}, so none crosses the
boundary of $\mathcal P$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:complete}]
At every $X$ with the indicated zero set, $w$ and
$d$ are right equivalent as above. Every incident
positive chamber has a lift satisfying
\eqref{eq:conespan}, so preserves $\mathcal P$
by Proposition~\ref{prop:coneregion}. Translations
by the zero letters preserve it too, since every
exiting letter is conjugate to $s$. This works for
any proposed finite complete arrangement giving
constancy, using sign change on the zero coordinates.
The join thus separates $w$ from $d$. Inversion
gives the left assertion.
\end{proof}

\begin{example}\leavevmode\label{ex:exacttri}
Fix an odd $r\ge3$, with $m_{st}=r$, $m_{sz}=2r$ and $m_{tz}=\infty$. Write
$a=|L(s)|=|L(t)|$ and $b=|L(z)|$. On the positive
quadrant the required ratios $b/a$ are
\[
                         1,\qquad (2r-1)/r,\qquad r.
\]
The second comes from $rb-(r-1)a=ra$ and the third
from $b=ra$. For $0<b<a$ the values of $w_{\{s,z\}}$,
$w_{\{s,t\}}$ and $[s,z]_{2r-1}$ differ from $ra$ by
$rb,0,-(r-1)b$, respectively. All three coincide at $b=0$.
The one-sided generation formula holds at $a=0<b$
and at the origin. At $b=0<a$ it fails, while the
two-sided formula holds on both axes.
\end{example}

\section{A test for generation at an individual weight}
\label{sec:twodfaces}

\subsection{The rank-two factor maximum at a zero coordinate}
\label{sub:geomzero}

Again suppose all finite standard parabolics have rank at
most two. We allow identifications of the parameters on
unions of simple conjugacy classes. In this subsection we
use the corresponding coordinates and vary them independently.
Let $X$ be nonnegative with zero set $I$. Define $m_X$ by
specializing the finite maximum of the factor forms,
including both orientations of the even alternating words.
Take components under simple steps at equal maximum, on
the right, on the left or on both sides. In the incident
chamber joins include translations by $W_I$ on the indicated
side or sides.

\begin{lemma}\label{lem:geompizero}
With the notation of Section~\ref{sub:zero}, write
$w=\pi(w)g$, $\pi(w)\in\widetilde W$, $g\in G=W_I$.
Then all finite standard parabolics of $\widetilde W$
have rank at most two and
\[
               m_X(w)=\widetilde m_X(\pi(w)),
\]
where the right side is the positive factor maximum
in $\widetilde W$. Right components in $W$ are precisely
$\widetilde D G$ for right components $\widetilde D$
in $\widetilde W$. Each has a shortest member which is
a prefix of every member, and all its proper prefixes
have strictly smaller value.
\end{lemma}
\begin{proof}
For the rank bound, use finite subgroup containment
from Section~\ref{sub:weight}, as in the proof of
\cite[Theorem~5.14]{SeriesII}. Here there is a short
argument specific to dimension two. A spherical triple
of generators of $\widetilde W$ would conjugate into a
finite dihedral standard parabolic of $W$. Its three
generators would be reflections there, since each has
odd length in $W$. A spherical triple has a commuting pair
$r,s$. Otherwise the sum of its three simple roots has
nonpositive squared norm in its standard representation,
contrary to positive definiteness. In
a finite dihedral group two distinct commuting reflections
multiply to a central half-turn. Thus $trs=rst$ for the
third generator $t$. These are reduced words on distinct
letters of $\widetilde S$, so the word property forces
$t$ to commute with both $r$ and $s$. Three distinct
pairwise commuting reflections cannot occur in a dihedral
group, since a line has only one perpendicular direction.
This proves the rank bound.

A reduced word for $w$ projects to a reduced word for
$\pi(w)$ by deleting letters in $I$ and conjugating the
others by the accumulated deleted product. In a mixed
pair $X(s)>0=X(i)$, $m_{si}=2k\ge4$, the only additional
maximum needed besides the singletons is $kX(s)$.
Use the factor
\[
                         d=[s,i]_{2k-1},
\]
also present in the full longest word. It projects to
a longest word on $s,isi$ of exponent $k$, up to
simultaneous conjugation by $G$. A mixed commuting pair
requires only a singleton. Positive factors project
by a common conjugation. This gives the inequality
from left to right.

Conversely every attaining factor in the positive
system is a $G$-conjugate of the projection of one of
these factors $d$ or of a positive factor in $S$.
Indeed use the matrix rule of Section~\ref{sub:zero}.
Over two distinct letters the representatives may be
chosen equal. Over one letter the pair is conjugate to
$s,isi$, and equal weights on these two generators
require only singletons and the longest word.
If $\pi(w)=u\cdot h\pi(d)h^{-1}\cdot v$ for $h\in G$
with the dots in the positive system, write
$d=\pi(d)g_d$ and use in $W$ the product
\[
                 (u h)\ d\ (g_d^{-1}h^{-1} v g).
\]
Concatenating reduced expressions uses the minimum
possible number of letters outside $I$, by the length
count of Section~\ref{sub:zero}. Reduction by deletion
can therefore remove only zero letters. None can be
deleted in $d$, since deleting any internal $i$ in the
mixed word leaves consecutive $s$'s. This proves the
reverse inequality. In particular right translation
by $G$ preserves the maximum, and inversion gives the
left assertion.

A simple right step projects to a simple right step
or equality. Conversely each simple right step in
$\widetilde W$ lifts after adjusting the final group
component by right translation in $G$. This proves the
claim about components. Theorem~\ref{th:angdiamond}
applies to the positive system, since every finite
path and all the relevant prefixes lie in a finite-rank
standard parabolic, where the maxima are unchanged by
the word property. The last assertion now follows by
the deletion argument of Lemma~\ref{lem:liftprefix}
applied to components. That argument uses only the
projection, equality of the two maxima, and the
shortest prefix for each positive component.
\end{proof}

\begin{corollary}\label{cor:gramzero}
At every nonnegative ordered weight in dimension two,
the right cells are exactly the components for right
simple steps at constant $m_X$. Each has a unique
shortest member, a prefix of every member. The
criterion~\eqref{eq:weakmeetcell} holds.
\end{corollary}
\begin{proof}
For the positive system use Theorem~\ref{th:twod} on
finite subsets of $\widetilde S$. Equivalences pass to
the union since every finite list of witnessing arrows
lies in a finite-rank parabolic. Conversely a step at
equal maximum lies in such a parabolic and the maximum
is unchanged there. Use~\eqref{eq:zero} and
Lemma~\ref{lem:geompizero}. The common-prefix criterion
follows by taking the greatest common prefix as in
Lemma~\ref{lem:liftprefix}.
\end{proof}

\begin{theorem}\label{th:geomzero}
For the factor maximum, two-sided generation holds at
every nonnegative point. Both one-sided generation
assertions hold if there is no configuration
\eqref{eq:obstruction}, using the indicated parameter
classes. In particular these statements apply to cells
by Corollary~\ref{cor:gramzero}.
\end{theorem}
\begin{proof}
A step at constant maximum in a chamber remains at
constant maximum on its boundary, by taking the maximum
of the specialized finite list of forms. The translations
preserve this maximum by Lemma~\ref{lem:geompizero}.
Thus the join refines the primary partition.
We use induction on length to connect a word $w$ to
the shortest member of its right component, using the
two-sided join in general and the right join whenever
there is no configuration. By Lemma~\ref{lem:geompizero}
we need only consider $w$ with a proper prefix at the
same maximum. A right descent in $I$ gives a shortening
by translation. A proper prefix at equal maximum in
an incident positive chamber also gives a shortening,
and refinement allows induction.

Thus $w$ has only positive right descents and is shortest
in its component in every incident chamber. The direction
argument in Section~\ref{sub:LRgen}, with
Lemma~\ref{lem:angsuffix} for~\eqref{eq:Rsuffix}, shows
that its right descents must be a pair $K$ and the
attaining suffix in every incident chamber must be $w_K$.
Moreover all forms attaining in any proper prefix at the
same primary level must be of the shape
\[
       m A-(m-1)Z,\qquad m\ge2,\qquad Z(X)=0,
\]
where $A$ is the common positive coordinate of the
letters of $K$ and $m$ is their exponent.
Indeed a
different positive part could be made strictly larger
than the suffix by varying the positive coordinates.
A mixed longest word with the same positive part would
be larger already, and an identical form would persist
in every chamber. This proves the one-sided assertion
when there is no configuration.

For the two-sided assertion fix an incident positive
chamber with integral representative $Y$. Write
$w=p\cdot w_K$. Take $v=w s$ for $s\in K$ with
$m_X(v)=m_X(w)$, and choose in $v$ a factor attaining
$m_Y(v)$. By the preceding paragraph it is
$d=[r,i]_{2m-1}$ with $r$ of class $A$, $i$ of zero
class $Z$ and $m_{ri}=2m$. We claim that one can write
\[
             v=h\cdot d\cdot q,\qquad
                   h\text{ a prefix of }p.
\]
Let $O$ be the centre of the terminal polygon of $w$,
and take the gallery to $v$ through $p$. If all marked
walls of $d$ are crossed in $p$, use
Lemma~\ref{lem:angpull} at $Y$. Otherwise exactly one
marked wall $D$ is crossed after $p$, since the two
polygons differ. It is the last marked wall, and we
show that it is the first wall crossed after $p$.
If the first wall $M$ there is different, the same
order reversal as in the first paragraph of the proof
of Theorem~\ref{th:angdiamond} gives an intersection
of $M$ with the first marked wall, occurring in $v$
on the initial side of $D$. The angle there and the
one at the centre of $d$ sum to at least $\pi$ by
\eqref{eq:angcost} and~\eqref{eq:angattain}, both
applied with $E=m_Y(v)$, since $M,D$ have the same
weight. The positive angle at $O$ is impossible.
This proves the assertion about $D$. The order of the
terminal walls cannot change in $v$, as one wall is
missing. Thus in any gallery exhibiting $d$ the prefix
before $d$ has no terminal wall and is a prefix of $p$.

Now $b=h^{-1}w$ has prefix $d$ and suffix $w_K$.
At $Y$ its maximum is $m A(Y)$, equal to that of $w$.
We have $i b=i\cdot b$, since otherwise $i,r$ are both
left descents of $b$ and the resulting longest prefix
would have larger maximum. By zero translation
$m_X(i b)=m_X(w)$. At $X$ every attaining form in $w$
is $m A$ or $m A-(m-1)Z'$ for some zero coordinate
$Z'$. Indeed it cannot exceed $m A$ in any positive
lift, so its positive part must be $m A$.

The prefix $i d$ of $i b$ gives $m(A+Z)$. Every newly
attaining factor of $i b$ at the primary level has
this same form. By exchange on deleting the initial
$i$, a new factor must be a mixed longest word involving
a letter of class $Z$, since an internal deletion in
an alternating word is impossible and the heavy endpoints
of a shorter attaining factor are positive. Deletion
inside this longest word leaves in $b$ a shorter alternating
word of the same primary value, or a singleton in the
commuting case. Its positive part must be $m A$, proving
the assertion. Thus $i b$ and $i d$ have equal maximum
at $Y$. The required path in the two-sided join is
\[
 w\ \sim_L^Y\ b\ \longleftrightarrow\ i b\
     \sim_R^Y\ i d\ \longleftrightarrow\ d\
     \sim_{LR}^Y\ v .
\]
Here $\sim^Y$ denotes the indicated component relation
and the unlabelled arrows are left translations by $i$.
Induction on $v$ finishes the proof for right components.
Use inversion and take the join.
\end{proof}

\subsection{An exact test with one positive class}
\label{sub:geommatch}

Keep the rank-two maximum and the parameter classes of
Section~\ref{sub:geomzero}. Suppose $X$ is positive on
just one class $P$, normalized to weight one, and zero
on $I=S\setminus P$. We first give a criterion at one
word. It explains why a local affine subdiagram need
not settle the generation question for the whole group.

Take the positive lift $Y$ having weight one on $P$
and a common sufficiently small weight $\epsilon>0$
on $I$. On a primary level $m\ge2$ the only possible
values at $Y$ are
\begin{equation}\label{eq:geomtier}
 L=m-(m-1)\epsilon,\qquad M=m,\qquad
 U=m+m\epsilon .
\end{equation}
We call them the lower, middle and upper values. The
corresponding factors are the words $[s,i]_{2m-1}$
with $s\in P$, $i\in I$, $m_{si}=2m$, the longest
words of exponent $m$ on $P$, and the full longest
words of exponent $2m$ on these mixed pairs. A word
takes the largest of the values present. Every incident chamber keeps the three kinds of
attaining factors in the strict order of~\eqref{eq:geomtier},
although it can distinguish two zero coordinates. Two
chamber indices of equal maximum must therefore have the
same tier at $Y$. Projecting each constant-value step in
this way puts the entire chamber component in a single
$Y$-component. Conversely
Corollary~\ref{cor:angjoin} puts each $Y$-component
in the incident chamber join at $X$. Thus we can use
just $Y$-components and translations by $I$.

Consider a shortest member $w$ of a middle right
$Y$-component with a proper prefix of lower value.
Then $w=p\cdot w_K$ with $K\subset P$ of exponent $m$,
by the attaining suffix property. Denote its terminal
polygon centre by $Z$. We need the following condition
on a proper prefix of $w$.
\begin{equation}\label{eq:geommatch}
 \begin{gathered}
  b\cdot d\text{ is a proper prefix},\qquad
  d=[s,i]_{2m-1},\quad s\in P,\quad i\in I,\quad m_{si}=2m,\\
  \text{the wall of the last edge of }b d
       \text{ in this expression passes through }Z .
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:geommatch}
If $w$ connects to a lower element in the right join,
then~\eqref{eq:geommatch} holds. Moreover the wall
$\mathscr L$ dual to the edge from $b d$ to $b d i$
meets both extreme walls of the terminal polygon in
the crossing order. Each intersection has exponent
$2m$, and the two walls meeting there are consecutive
directions.
\end{lemma}
\begin{proof}
There is no translation edge between the middle and
lower values. Indeed deletion of a zero letter by
exchange cannot remove a longest factor on $P$.
Translation at unchanged value stays in one right
$Y$-component. For an upper component its shortest
member ends in an attaining mixed longest word,
say $h=v\cdot w_{\{r,j\}}$ with $j\in I$. A
translation to a smaller value from $y=h\cdot u$
must decrease length. For the translating letter
$j'\in I$, exchange deletes a letter in this copy
of $w_{\{r,j\}}$, since otherwise an upper factor
survives. Write $J=\{r,j\}$. The remaining subword of
$w_J$ is reduced of length $\ell(w_J)-1$, so it represents
$w_J t$ for some $t\in J$. Cancelling $v w_J$ gives
$u j'=t u$. This product is length-additive since $u$ is
shortest in $W_J u$. The letters $t,j'$ are conjugate,
and $j$ is the only zero letter of $J$. Hence $t=j$
and the endpoint is $x=h j\cdot u$.

Now $h j$ has the primary value $m$ and is below the
upper value by shortestness. If it is at the middle
value, all exits to smaller values lie in its single
middle component. If it is at the lower value, the
upper component has a direct edge to that value.
Consequently a path as in the statement requires an
upper component with $h j$ lower and a middle exit $x$
in the component of $w$. In particular $w$ is a
prefix of $x$.

Choose a gallery to $x$ beginning with $v$ and then
the block $[r,j]_{2m-1}$ of $h j$. The remaining
word $u$ is a succession of blocks transporting
$j$ to $j'$. Indeed, if $u\ne1$, let $t$ be its
first letter. The two left descents of $j u=u j'$
give a longest prefix on $J=\{j,t\}$. Write
\[
       u=(j w_J)\cdot u_1,\qquad
       u_1j'=j_1 u_1,\qquad j_1=w_J j w_J\in I .
\]
Length adds in the last conjugation equation.
Continue until the word is exhausted.

The wall $\mathscr L$ dual to $xy$ runs through all the
block centres, including that of the first block
$[r,j]_{2m-1}$. Each block follows the polygon boundary
between opposite edges dual to $\mathscr L$, crossing
every wall there except $\mathscr L$. Each centre occurs
in $y$ by inserting the moving letter before the block.
The diameters follow a geodesic in the wall tree
$\mathscr L$, since consecutive polygons differ by
reducedness. Write $V$ for the open side containing
$1,x$. A block crossing a positive wall has the form
$[s,i]_{2l-1}$ with $m_{si}=2l$, $i\in I$, $s\in P$,
$l\le m$, by the primary bound in $y$.
Other blocks cross only zero walls.

Let $N,D$ be the first and last walls of $Z$ in the
chosen gallery to $x$. The centre $Z$ lies in $V$.
The wall $D$ must be crossed in $u$, by
Lemma~\ref{lem:angpull} applied at $Y$, since $h j$
has the lower value. Put $Q=D\cap\mathscr L$.
Suppose $N$ is crossed in $v$. Denote the first block
centre by $O$ and its first wall by $H$. The angle at
$O$ between $H$ into $V$ and $\mathscr L$ towards $Q$
is $\pi-\pi/(2m)$, by the first and missing edges of
the block. The angle between $D,\mathscr L$ at $Q$ is
at least $\pi/(2m)$. Thus $H,D$ cannot meet in $V$.

In a gallery exhibiting $Z$ in $x$, the wall $H$ must
precede the entire half-boundary. Otherwise $H,D$
would reverse order, giving an intersection in $V$.
Hence $C=H\cap N$ occurs in $x$. It lies on the
initial side of $D$, since $O$ lies there and the
segment from $O$ to $C$ in $H$ misses $D$. Also $Q$
lies on the final side of $N$, since $N$ was crossed
earlier and cannot meet $D$ twice. In quadrilateral
$OQZC$ the respective lower bounds are
\[
       \pi-\frac{\pi}{2m},\qquad
       \frac{\pi}{2m},\qquad
       \pi-\frac{\pi}{m},\qquad
       \frac{\pi}{m}.
\]
The last follows from~\eqref{eq:angcost} at $Y$, since
$H,N$ are positive and $x$ has value $M$. All four
are equalities. Thus $C$ is a full polygon of exponent
$m$ on $P$. Indeed in a mixed polygon through $H,N$
the exponent would be $2l$ with $l<m$, since $x$ has
no upper factor, and the two positive directions would
be separated by at least $\pi/l$.

At $C$ the ray of $H$ towards $O$ points to the final
side of $N$, and the ray of $N$ towards $Z$ to the
final side of $H$. Since their angle is $\pi/m$,
the intersection of the two final half-spaces inside
the polygon is the single sector bounded by these
consecutive rays.

We justify the resulting crossing order in the chosen
gallery by projecting to the finite dihedral residue
$gW_F$ of this polygon. For any vertex $v$, write
$g^{-1}v=a\cdot u$ with $a\in W_F$ and $u^{-1}\in W^F$.
Then $ga$ is the gate of $v$ in $gW_F$, since
\[
  \ell(b^{-1}g^{-1}v)=\ell(b^{-1}a)+\ell(u)
                         \qquad(b\in W_F).
\]
The gate and $v$ are on the same side of every wall
through $C$. Otherwise a polygon vertex on the other
side of such a wall from the gate would admit a reduced
path to $v$ through the gate crossing that wall twice,
by the displayed length equality. When a gallery edge
crosses a wall not through $C$, the two gates are thus
identical. When it crosses a wall through $C$, the two
gates are adjacent in the polygon since precisely that wall
separates them. Since $C$ occurs in $x$, all $m$ walls
through $C$ separate $1$ from $x$. Their gates are
therefore opposite polygon vertices, and deleting
repetitions from the projected gallery gives one of
the two shortest half-boundaries between these vertices.
The gate of $x$ lies in the sector just identified.
In either half-boundary the first and last crossed
walls are precisely the two walls bounding this terminal
sector. As $N$ is crossed before $H$ in the chosen
gallery, the first is $N$ and the last is $H$. Thus
all walls through $C$ are crossed by the prefix through
$H$. Lemma~\ref{lem:angpull} at $Y$ now contradicts
the lower value of $h j$.

It follows that $N$ is crossed in a block. Write
$B=N\cap\mathscr L$ for its centre. This block precedes
the one at $Q$, since $N,D$ already meet at $Z$.
In triangle $BQZ$ the angle at $Z$ is $\pi-\pi/m$,
since $B$ is on the initial side of $D$ and $Q$
on the final side of $N$. The other two angles are
at least $\pi/(2m)$. Equality forces exponent $2m$
at both ends, with $N$ dual to the last edge of its
block $d$ and $D$ dual to the first of its own block.

Finally every wall crossed before $N$ belongs to
$\mathcal W(w)$. Otherwise that wall is crossed after
all the walls of $Z$ in a gallery through $w$. It
would meet each of them at a centre occurring in $x$,
contradicting the open semicircle argument of
Lemma~\ref{lem:angpull} applied to $Z$ at $Y$.
Thus the prefix $b d$ through $N$ is a prefix of $w$,
proper since $D$ is still missing. This proves
\eqref{eq:geommatch} and the assertion about $\mathscr L$.
\end{proof}

\begin{corollary}\label{cor:geomtransport}
One can decide, for the specified $w$, whether its right
join class meets the lower value.
\end{corollary}
\begin{proof}
Try its finitely many prefixes~\eqref{eq:geommatch}.
For each, take $N$ to be the last wall of $b d$.
Require it to be an extreme wall at $Z$ and call the
other extreme $D$. With $\mathscr L$ dual to the edge
from $b d$ to $b d i$, require the intersections
$B=N\cap\mathscr L$, $Q=D\cap\mathscr L$ and the angles
in Lemma~\ref{lem:geommatch}. Whether two distinct walls
meet is decidable. Their reflections generate a finite
group exactly in this case, by finite subgroup containment
in Section~\ref{sub:weight} and the polygon model. It
suffices to test whether the product raised to
\emph{some} finite pair exponent is the identity.
Indeed the rotations in a finite dihedral parabolic
have orders dividing its exponent. A centre of intersection, if
present, can then be found by enumeration.

Follow the unique path in the wall tree from $B$ to $Q$.
Require it to proceed first through the midpoint of the
edge from $b d$ to $b d i$. Follow the corresponding
polygon blocks on the side of $b d$ up to and including
the block at $Q$. Starting at $b d$, this gives an
endpoint $z$ and a final edge of label $i'\in I$ dual
to $\mathscr L$. Test
\[
 w\text{ is a prefix of }z,\qquad m_Y(z)=M,\qquad
 b d i\text{ is a prefix of }z i',\qquad m_Y(z i')=U .
\]
These conditions suffice since $b d$ has the lower value
by shortestness of $w$, and $b d i$ has the upper value
by translation at $X$ and the mixed longest suffix.
The path uses $w,z,z i',b d i,b d$ in this order.
Conversely the construction in Lemma~\ref{lem:geommatch}
gives these tests with the gallery stopped at $Q$.
Indeed the resulting prefix of $x$ has crossed all
the walls of $Z$, so has the middle value by
Lemma~\ref{lem:angpull} at $Y$ and contains $w$ as
a prefix. Inserting the moving letter gives the
corresponding upper prefix of $y$.
\end{proof}

\begin{theorem}\label{th:geomaxis}
Suppose there is just one positive parameter class $P$.
Both one-sided generation assertions for the factor
components hold if and only if one of the following
conditions holds.
\begin{enumerate}
\item There is no configuration~\eqref{eq:obstruction}.
\item The entire diagram consists of $s,t\in P$ and
$i\in I$, and up to interchanging $s,t$ one has
\[
             (m_{st},m_{si},m_{ti})=(3,6,2)
                        \quad\text{or}\quad (2,4,4).
\]
\end{enumerate}
The second triple requires an identification of two
intrinsic parameter classes.
\end{theorem}
\begin{proof}
The first condition suffices by
Theorem~\ref{th:geomzero}. Assume a configuration,
writing $s,i$ for the mixed pair of exponent $2m$
and $K$ for the positive pair of exponent $m$.
Put $d=[s,i]_{2m-1}$. A shortest middle word $w$
with a proper lower prefix belongs to the same right
$X$-component as that prefix. We use
Lemma~\ref{lem:geommatch} to obstruct the corresponding
join. All word checks below take place on the indicated
letters, but the lemma is applied in the whole group.

Suppose first $s\notin K$. If $m=2$ and $s$ commutes
with an endpoint of $K$, we have an incident configuration
using that endpoint and $s$, treated below. Otherwise take
\[
                            w=d w_K .
\]
The only braid apart from the one on $K$ is a possible
swap of the final $s$ of $d$ with the first letter of
$w_K$. Indeed $s$ cannot commute with both endpoints
by the rank bound. An endpoint commuting with $s$ cannot
commute with $i$ for the same reason. The swap is thus
blocked on the left by $i$ and on the right by the
other endpoint. The only extra longest factor is this
commuting pair when $m>2$. No cancellation is possible,
so the word is reduced. Both length-one shortenings
from the right have at most the lower value, while $d$
is a lower prefix. The only mixed factor as in
\eqref{eq:geommatch} is the initial $d$, since all
$m-1$ letters $i$ are required and the swap, if made,
breaks the alternation. Its walls have all been crossed
before the terminal polygon, so the matching fails.

Now let $K=\{s,t\}$. Use
\[
               w=(si)^{m-1}w_K=d[t,s]_{m-1}.
\]
Apart from the terminal braid there is at most the
swap of $i,t$ when the last block starts in $t$.
If present it gives $stis$ across the junction and
no further braid. The value of the commuting pair is
below $M$. Thus $w$ is shortest at $M$ with lower
prefix $d$. The only possible match is this $d$.
In the frame based at $d$, the reflection in
$\mathscr L$ is $i$, and that in the last wall $D$ of
the terminal polygon is $s t s$. Indeed in the frame
just before crossing its first wall $s$, the last wall
is the wall of $t$. For $m\ge3$ the two roots at $d$
have inner product
\[
             (\alpha_i,s(\alpha_t))
                    =-c_{it}-2c_{st}c_{is}.
\]
For $m\ge4$ this is less than $-1$, and for $m=3$
it is less than $-1$ unless $m_{it}=2$, since
$m_{it}$ is even or infinite. Such walls cannot
meet, as a finite dihedral subgroup has positive
definite root span by Section~\ref{sub:weight}.
For $m=2$ the two reflections are $i,t$ and their
product must have order four by
Lemma~\ref{lem:geommatch}. This leaves precisely the
two triples of the statement.

We next exclude every additional generator $u$ outside
such a triple. For $m=2$ label $K$ so that
$m_{su}\ge m_{tu}$ and use this $s$ in $d$.
The witnesses have the form
\[
                          w=d\, f\, w_K .
\]
Take $f=u i$ if $m_{iu}>2$. If $m_{iu}=2$, take $f=u$
except that we use $u t i u$ when $m=2$, $u\in I$ and
$m_{su}=m_{tu}=4$, and $u t u$ when $m=3$ and $u\in P$.
These extensions separate the initial mixed factor from the
terminal positive polygon. In the first exceptional case
the longer word prevents a new lower factor $s u s$.
In the second, $m_{tu}=\infty$, so the two copies of $u$
cannot pass through the separating $t$.
Here is a finite braid test for these assertions. At each adjacent
pair exchange the alternating block of the prescribed length if
present, continuing until the set of words is closed. Check for
equal consecutive letters and mark all alternating factors of full
length or of length one less at an even exponent with the heavier
letter first and last. It suffices to use $2,\ldots,16,\infty$ for
the three new exponents, retaining the parity restrictions on finite
edges and excluding spherical triples. Indeed a larger finite
exponent can be replaced by infinity since these words have length
at most eleven. This replacement can only relax the restrictions
on the diagram.

For $m=2$ the moves are the terminal swap and, in $u t i u$, the
swap of $i,u$. If $m=3$ and $m_{iu}=2$, only the terminal braid
occurs. In the remaining case the endings after $u$ before further
swaps are $i s t s,i t s t,t i s t$. The only possible further move
is a swap of $u$ with the last $s$ of $d$ or with the $t$ in the
third ending. These two commutations cannot both hold. There is no
cancellation. The marks give just the terminal polygon at the
middle value, no larger value, and only the initial $d$ for a
mixed lower factor as in~\eqref{eq:geommatch}. Thus $w$ is reduced.
Any proper prefix therefore loses the middle value, since
crossing all the walls of the terminal polygon already
requires the whole prefix through $w_K$ by
Lemma~\ref{lem:angpull}. The only possible match in
\eqref{eq:geommatch} uses the original $d$, whose walls
precede the terminal polygon. This excludes every extra
letter in the whole system, even when a path is allowed to
leave the displayed generators.

Finally suppose the entire diagram is one of the two
triples. The shortening argument of
Theorem~\ref{th:geomzero} reduces the question to
shortest middle words with a proper lower prefix.
For $(2,4,4)$, a word at the lower value containing
$d=s i s$ can have no adjacent letter on either side.
Indeed it would give cancellation, a mixed longest
factor, or the pair $s,t$. Allowing interchange of
$s,t$, the only middle word to consider is $d t$.
Put $d'=t i t$. Then $d d'$ has only the swap of
$s,t$, has the middle value and ends in $t$ in every
expression. Hence $d d' i$ is reduced and has the
upper value, since $d d'i=d i d'$.

For $(3,6,2)$ a lower word containing $d=s i s i s$
is $h d h'$ with $h,h'\in\{1,t\}$. Indeed the only
possible first extension is $t$, and a further $s$
gives a middle factor while a further $i$ commutes
past $t$ to give an upper one. The inverse argument
applies on the left. Removing one last letter from
the terminal $w_K$ of a shortest middle word as above
must leave a lower word ending in $s t$ or $t s$.
Thus the words in question are $h d t s$ with
$h\in\{1,t\}$. The word $h d t d$ is reduced of
middle value with no final $i$. Indeed the central
$s t s$ can be replaced by $t s t$, after which
either or both of the new $t$'s can interchange with
the adjacent outer $i$. These are all expressions.
Thus $h d t d i=h d i t d$ has the upper value.
The two right paths at the respective triples are
\[
\begin{aligned}
 d &\longleftrightarrow d i
       \sim_R^Y d d' i \longleftrightarrow d d'
       \sim_R^Y d t ,\\
 h d &\longleftrightarrow h d i
       \sim_R^Y h d t d i \longleftrightarrow h d t d
       \sim_R^Y h d t s .
\end{aligned}
\]
The unlabelled steps are right translations by $i$.
These paths allow the required shortening, and
inversion proves the left assertion.
\end{proof}

\begin{corollary}\leavevmode\label{cor:geomglobal}
With the intrinsic parameter classes, the one-sided
generation formulas for the Kazhdan--Lusztig cells
hold at every point exactly when there is no
configuration~\eqref{eq:obstruction} for any union
of zero classes, or the entire diagram is the affine
triple with exponents $2,3,6$.
\end{corollary}
\begin{proof}
In any configuration retain only its positive class,
putting all other weights zero. Theorem~\ref{th:geomaxis}
applies and the triple with exponents $2,4,4$ has
distinct intrinsic classes on its commuting pair.
For the converse use Theorems~\ref{th:geomzero}
and~\ref{th:geomaxis}. The triple with exponents
$2,3,6$ has just two classes.
\end{proof}

\subsection{The test at an individual weight in dimension two}
\label{sub:geompoint}

We continue with the rank bound of
Section~\ref{sub:geomdiamond}. We need one more
property of the positive factor maximum. A marked wall
of a singleton will mean the wall crossed at that letter.

\begin{lemma}\label{lem:geomcone}
Take strictly positive weights. Let $w=p\cdot w_K$
where $K$ is a finite pair of exponent $m\ge2$ with
both weights $a$, and let $O$ be the centre of $pW_K$.
Put $E=ma$. Suppose that for both $r\in K$, no
attaining factor of value $E$ in $p r$ marks the wall
of the edge from $p$ to $p r$.

Let $w$ be a prefix of $y$, with $m_X(y)=E$. Suppose
$x$ is obtained from $y$ by deleting a last letter,
$w$ is not a prefix of $x$ and $m_X(x)=E$. Then the
wall deleted is one of the two extreme walls at $O$
in crossing order. All the marked walls of every
attaining factor in $x$ belong to $\mathcal W(p)$.
\end{lemma}
\begin{proof}
The deleted wall $\mathscr L$ is in $\mathcal W(w)$.
If crossed in $p$, it changes order with every wall
at $O$, contradicting the open semicircle argument of
Lemma~\ref{lem:angpull} for the attaining polygon at
$O$. Thus it is one of its walls, and must be an
extreme one since it can be crossed last. Write
$y=p\cdot w_K\cdot u$ and choose the half-boundary at
$O$ ending in the edge dual to $\mathscr L$, of label $r$.
Writing $x=y s$ we have $r u=u s$ with length addition.
Indeed the two edges dual to $\mathscr L$ give the
conjugation equation, and $u$ is shortest in $W_K u$.
Thus $x=p\cdot(w_K r)\cdot u$. Use the block
decomposition of Lemma~\ref{lem:geommatch} along
$\mathscr L$, starting at $O$. The argument there for
transporting a letter uses only the two left descents.
All these block centres occur in $y$. Write $H$ for
the first wall in $w_K r$, and $V$ for the open side
of $\mathscr L$ containing $1,x$.

Suppose an attaining factor in $x$ marks a wall outside
$\mathcal W(p)$. It cannot be a singleton, as every
such wall meets $\mathscr L$ in a polygon occurring in
$y$. Let $Z$ be its centre and $N,D$ its first and
last marked walls in the chosen gallery, of weights
$c,b$ respectively. The last one $D$ is outside
$\mathcal W(p)$. Its intersection with $\mathscr L$
differs from $Z$. Otherwise the factor either uses
$\mathscr L$, or is shorter than a full word at a centre
occurring in $y$ and so has value less than $E$.
Thus $Z\in V$.

Suppose $D$ passes through $O$. Then $O$ cannot occur in
$x$, and $N$ must lie in $\mathcal W(p)$ since two distinct
walls cannot meet at both $O$ and $Z$. As $D$ is the last
marked wall, all marks have been crossed in $p\cdot(w_K r)$.
Lemma~\ref{lem:angpull} realizes the factor in this prefix.
The first triangle argument of Theorem~\ref{th:angdiamond}
now gives $D=H$. It uses the mark $D$ outside $p$ and the
missing terminal wall $\mathscr L$, so it applies even if
$p$ already has value $E$. All the marks have thus been
crossed in the prefix through $H$, contrary to
Lemma~\ref{lem:angpull} and the hypothesis on the two
neighbours of $p$.

Thus $D$ is crossed in $u$. Put $Q=D\cap\mathscr L$.
If $N$ is crossed in $w_K r$ or $u$, its intersection
$B$ with $\mathscr L$ precedes $Q$. It lies on the initial
side of $D$, and $Q$ is on the final side of $N$.
Triangle $BQZ$ has angle sum at least
\[
 \frac{\pi(a+c)}{2E}+\frac{\pi(a+b)}{2E}
                  +\pi-\frac{\pi(b+c)}{2E}>\pi
\]
by~\eqref{eq:angcost} and~\eqref{eq:angattain}.

So $N$ was crossed in $p$. At $O$ the angle of $H$
into $V$ with $\mathscr L$ towards $Q$ is $\pi-\pi/m$.
The intersection of $H$ and $D$ cannot occur in $x$.
Otherwise the triangle with this third vertex and
$O,Q$ has angle sum at least
$\pi-\pi/m+\pi(a+b)/E>\pi$. Moreover $H$ cannot
pass through $Z$. For a full polygon this was just
proved, and for a shorter factor $b$ is its heavy
weight, so $a\le b$. The angles at $O,Q$ alone
would then sum to at least $\pi$.

Consequently in a gallery exhibiting the factor in $x$
the wall $H$ precedes the entire factor, as it cannot
change order with $D$. Thus $C=H\cap N$ occurs in
$x$, on the initial side of $D$ by the same order
constraint. Also $Q$ lies on the final side of $N$.
In quadrilateral $OQZC$ the respective angle bounds are
\[
 \pi-\frac{\pi}{m},\qquad \frac{\pi(a+b)}{2E},\qquad
 \pi-\frac{\pi(b+c)}{2E},\qquad\frac{\pi(a+c)}{2E}.
\]
All are equalities. In particular the polygon at $C$
has value $E$ and $H,N$ are consecutive directions
there. Nonconsecutive directions give strict inequality
in~\eqref{eq:angcost} by positivity. The rays of $H$
towards $O$ and of $N$ towards $Z$ point to the final
sides of $N$ and $H$, respectively. Their consecutive
directions bound the single sector in both final
half-spaces. Apply the gate projection from the proof
of Lemma~\ref{lem:geommatch} to the residue at $C$.
Since $C$ occurs in $x$, the projected gallery, after
deleting repetitions, is a shortest half-boundary
between opposite vertices, ending in that sector.
Its first and last crossed walls are the two walls
bounding the terminal sector, in the order $N,H$,
since $N$ is crossed in $p$ before $H$. Hence the
prefix through $H$ has crossed all the walls at $C$.
By Lemma~\ref{lem:angpull} the full factor at $C$ is
already attained in this prefix. It marks $H$ in one of
the two neighbours of $p$, again a contradiction.
\end{proof}

\begin{proposition}\label{prop:geomfour}
Let $I=\{i\}$, let $\{s,t\}$ be an entire positive
parameter class of weight $a$, and suppose
\[
           m_{si}=6,\qquad m_{ti}=2,\qquad m_{st}=3.
\]
If $u$ is another positive letter of weight $c<3a$,
both one-sided generation assertions fail at $X$ for
the factor components. No restriction on the other
positive weights is necessary.
\end{proposition}
\begin{proof}
Use the positive kernel of Lemma~\ref{lem:geompizero}.
Write $s'=isi$. Set $d=s i s i s$, $D=\pi(d)=s s' s$.
We construct $w=d f w_{\{s,t\}}$ so that
$\pi(w)=p\cdot w_K$. If $m_{iu}>2$ take
\[
 f=t^{\delta_s}u s^{\delta_t}i,\qquad
 \delta_v=\begin{cases}1&m_{vu}=2,\\0&m_{vu}>2,\end{cases}
 \quad (v=s,t),\qquad K=\{s',t\}.
\]
The two exponents $\delta_s,\delta_t$ cannot both be one,
since $\{s,t,u\}$ would be spherical. If $m_{iu}=2$, take
$f=u t s u t u$ and $K=\{s,t\}$. In that case
$m_{tu}=\infty$ because $i$ commutes with both $t$ and $u$.
In either construction $p$ starts in $D$ and ends immediately
before the projected terminal polygon. The inserted letters
keep that polygon disjoint from the initial copy of $D$.
More explicitly, $p$ is $D$ followed by $f$ with its final $i$
deleted if present. The three letters $s,s',t$ have pairwise
exponent three. If $m_{iu}>2$ then $m_{s'u}=\infty$. In the case
$f=tui$ one has $m_{tu}\ge6$, and for $f=usi$ one has
$m_{su}\ge6$, $m_{iu}=\infty$. For $f=utsutu$ one has
$m_{su}=m_{s'u}\ge4$. These restrictions follow from the matrix
rule and the exclusion of spherical triples.

Close $p w_K$ under braid moves and inspect the alternating factors
as in Theorem~\ref{th:geomaxis}. Again exponents above sixteen
can be replaced by infinity since the original words have length
at most fourteen. The two triples $D,w_K$ admit their braids
independently and these give all four expressions. Indeed the
possible strings $tut$ for $f=tui$ and $sus$ for $f=usi$
are too short even for the shorter active factor. For
$f=utsutu$ the construction separates the triples by $ut$ and $utu$
on opposite sides of $s$. No cancellation occurs. The same check
on $p r$ for either $r\in K$ leaves only the braid of $D$. Since
$c<3a$, the initial polygon of $D$ is the only attaining one in
$p r$, and $p w_K$ has value $3a$. In the original word deletion
could therefore remove only zero letters. Its prefix $d$ is
reduced and it has at most one further zero letter. To exclude
a deletion involving that letter, the same braid test on
$d f w_{\{s,t\}}$ gives no adjacent equal letters. Hence $w$ is
reduced and $m_X(w)=m_X(d)=3a$. Thus $w$ is in the right
$X$-component of $d$, and the new wall at $p r$ is never marked
by an attaining factor.

Positive walls of a gallery and of its projection correspond
by their reflections, since the zero letters accumulated
before a positive edge conjugate its label in the projection.
Let $R$ be the middle of the three terminal walls and $P_0$
the wall between $d$ and $d i$. Their positive roots are
$d f(\alpha_s+\alpha_t)$ and $d(\alpha_i)$.
Put $\rho=c_{is}=\sqrt3/2$, $b=c_{iu}$, $g=c_{su}$ and
$h=c_{tu}$. For $f=ui,tui$ the inner product is
$(1-4b^2)\rho-2b(g+h)<-1$, since $b\ge\sqrt2/2$ and
$g+h\ge\sqrt3/2$. For $f=usi$ it is $-\rho-2(3g+2\rho)$.
Finally $u t u(\alpha_s+\alpha_t)$ has coordinates
$1,4(g+1),8g+6$ on $s,t,u$ for $f=utsutu$. Applying $uts$
gives the pairing $-\rho(16g^2+16g+3)$. Both last values
are also below $-1$. The inversion criterion in
Section~\ref{sub:weight} therefore prevents $R,P_0$ from
both separating a vertex from $1$.

Within the primary level $3a$ consider
\[
 \mathcal P=\{y:\pi(w)\text{ is a prefix of }\pi(y)\}.
\]
Right zero translations preserve this set. It contains
$w$ and misses $d$. By Theorem~\ref{th:twod} a chamber
equivalence is a path of right simple steps at constant
chamber value. Refinement keeps the path in the primary
level. Suppose one such step leaves $\mathcal P$, from
$y$ to $x$. It must delete a positive wall, since any
extension preserves the projected prefix and a zero step
does not change it. In the positive
kernel apply Lemma~\ref{lem:geomcone} to
$\pi(y),\pi(x)$ at the primary weight. It follows that
$R$ is still crossed in $x$, since only an extreme wall
of the last polygon can be deleted. Hence $P_0$ is not
crossed. Every wall of $p$ remains, so $p$ is still a
prefix of $\pi(x)$. In addition
every attaining factor in $\pi(x)$ has its marked
walls already crossed in $p$. By Lemma~\ref{lem:angpull}
and the property of $p r$ above, these are exactly the
three marked walls of $D$. A singleton is excluded as
$p$ has only the weights $a,c<3a$.

Take an attaining chamber factor in $x$. Its projection
has the primary maximum, with the same three positive
walls, by the projection rule. A mixed commuting pair projects to
a singleton. A tie of the two weights of a shorter
alternating factor at $X$ would also give an attaining
singleton. Both have just been excluded. In the original complex
these walls meet at the centre of the initial polygon
on $s,i$, so the factor must be in that polygon. Its
full longest word is excluded by the missing wall
$P_0$. Its chamber value is therefore $3A-2B$, where
$A,B$ are the chamber weights of $s,i$. $\pi(y)$ contains $w_K$ as a factor, so $y$ contains
the full positive factor on $s,t$ by the lifting
argument of Lemma~\ref{lem:geompizero}. Its chamber
value is at least $3A$. This contradicts equality
on the step, proving right separation. Inversion
gives left separation.
\end{proof}

\begin{theorem}\leavevmode\label{th:geompoint}
Suppose all finite standard parabolics have rank at most
two, and use the intrinsic parameter classes. At a
specified weight $X$, use the arrangement in
Theorem~\ref{th:twod}.
For each configuration~\eqref{eq:obstruction}, write
$m=m_{pq}$ and $a=X(s)$. Both one-sided generation
assertions hold at $X$ if and only if every such
configuration satisfies
\begin{equation}\label{eq:geomisolated}
 \begin{gathered}
  m=3,\qquad \{v\in S:X(v)<3a\}=\{s,t,i\},\\
       \{p,q\}=\{s,t\},\qquad
       (m_{st},m_{si},m_{ti})=(3,6,2).
 \end{gathered}
\end{equation}
Here $X$ is taken nonnegative by sign change.
\end{theorem}
\begin{proof}
The required cell descriptions are Theorem~\ref{th:twod}
and Corollary~\ref{cor:gramzero}. For necessity fix a configuration and put
$T=I\cup\bar s$, taking $\bar s$ as a subset of $S$.
The restriction of each of the specified right partitions
to $W_T$ is exactly its factor component partition.
Indeed the maximum restricts by the word property.
Two elements of $W_T$ in one ambient component have
its common shortest prefix in $W_T$ by
Theorem~\ref{th:angdiamond} and
Lemma~\ref{lem:geompizero}, so their connecting path
through this prefix is internal. By
Proposition~\ref{prop:joinrest} the right join restricts
to the corresponding join there. The classes in $T$
do not split, since every odd path in a retained class
is retained. In particular the pair with the obstruction
of Theorem~\ref{th:geomaxis} would still be separated
in the ambient group. Thus that theorem forces the
entire $T$ to be the triple with exponents $2,3,6$.
The other triple cannot have its commuting pair in one
intrinsic class. Proposition~\ref{prop:geomfour} now
excludes every additional letter below $3a$.

Conversely follow the shortening argument of
Theorem~\ref{th:geomzero}. The only case left there is
a shortest word in every incident chamber with a proper
prefix at the same primary value. It ends in the positive
longest factor of a configuration, and all primary
attaining forms on its proper prefixes of this value
are mixed lower forms. Under~\eqref{eq:geomisolated} the
value is $3a$. A letter of greater weight cannot occur,
and one of weight $3a$ would give an attaining singleton
on a proper prefix, since the terminal longest factor
uses only $s,t$. Thus the entire word lies in the affine
triple. Its shortening is given by the second path
in Theorem~\ref{th:geomaxis}, valid in the restriction
of every incident chamber. This completes the induction.
Inversion proves the other side.
\end{proof}

\begin{example}\label{ex:geomthreshold}
Take the triple $m_{si}=6$, $m_{st}=3$, $m_{ti}=2$,
and a fourth letter $u$ with $m_{su}=m_{tu}=4$ and
$m_{iu}=\infty$. At $X(i)=0$, $X(s)=X(t)=a>0$ and $X(u)=c>0$,
the one-sided joins give the wall partitions precisely for
$c\ge3a$. Figure~\ref{fig:geomthreshold} shows the four
generators and their weights. The affine triple
alone gives a positive kernel with exponents $3,3,3$.
The fourth letter changes generation only below the
indicated threshold. For $c<3a$ the two
separated words from Proposition~\ref{prop:geomfour} are
$s i s i s$ and $s i s i s u i s t s$. At equality
the singleton $u$ is itself an attaining factor, so the
strict inequality in~\eqref{eq:geomisolated} matters.
\end{example}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.75cm,y=1.38cm,
     vertex/.style={circle,draw,minimum size=6mm,inner sep=1pt},
     every edge/.style={draw},font=\small]
\node[vertex,label=below:{$a$}] (t) at (0,0) {$t$};
\node[vertex,label=below:{$a$}] (s) at (1.65,0) {$s$};
\node[vertex,label=below:{$0$}] (i) at (3.3,0) {$i$};
\node[vertex,label=above:{$c$}] (u) at (.825,1.18) {$u$};
\draw[thick] (t)--node[above] {$3$} (s)--node[above] {$6$} (i);
\draw (t)--node[left] {$4$} (u)--node[left] {$4$} (s);
\draw (u)--node[above,sloped] {$\infty$} (i);
\end{tikzpicture}
\caption{For the affine triple in Example~\ref{ex:geomthreshold},
$m_{ti}=2$. The additional letter $u$ obstructs both
one-sided joins exactly when $0<c<3a$.}
\label{fig:geomthreshold}
\end{figure}

\section{The remaining hyperbolic triangles}\label{sec:triangle}

Let the simple reflections be $r,s,t$, with $m_{rt}=2$,
$3\le m=m_{rs}<\infty$, $3\le n=m_{st}<\infty$ and
$1/m+1/n<1/2$. Allow interchange of $r$ and $t$. Infinite
exponents on the other two sides were covered by
Theorem~\ref{th:complete}.

For positive weights Gao and Xie describe critical
ratios and hyperplanes by equating factor values
\cite[\S\S9.3--9.4]{GaoXie}. We use the full arrangement
of comparisons and include its coordinate faces.

\begin{theorem}\label{th:triangle}
The arrangement of factor comparisons with signs and
coordinates gives Conjecture~A{\rm(a)}, refinement, two-sided
generation and the filtrations of \cite[Theorem~6.3]{SeriesIV} for
these groups. Both one-sided generation assertions hold
except in the case given, up to interchanging the ends
and changing signs, by
\begin{equation}\label{eq:exception}
        (m,n)=(2k,k),\qquad k\ge5\text{ odd},\qquad
                      X(r)=0<X(s)=X(t).
\end{equation}
For a diagram admitting such a weight no arrangement
satisfies A on the whole parameter space. In all other
diagrams B holds for the essential arrangement.
\end{theorem}

\subsection{The systems on the axes}\label{sub:axessystems}

Put $k=m/2$ and $l=n/2$ whenever the respective exponent
is even. Only unions of weight classes can vanish. A computer
calculation with the matrix rule of Section~\ref{sub:zero} gives
the following positive systems for the four proper nonempty zero
patterns up to reversal. The orders below are cyclic, with infinite
exponents on the diagonals. For $I=\{r\}$ the generators
$s,rsr,t$ give $k,n,n$, a hyperbolic triangle since $1/k+2/n<1$.
For $I=\{s\}$ the order $r,srs,sts,t$ gives $k,2,l,2$, and for
$I=\{r,t\}$ the order $s,rsr,rtstr,tst$ gives $k,l,k,l$.
For $I=\{s,t\}$ the conjugates $grg^{-1}$ are indexed by the
cosets $g\langle t\rangle$ in $W_I$, with neighbours
$gs\langle t\rangle,gts\langle t\rangle$. This gives an $n$-cycle
with exponent $k$, where $n=3$ forces $k\ge4$. The last three
systems satisfy~\eqref{eq:separate}. Corollary~\ref{cor:gramzero} applies
directly in the three original generators on every axis.

\subsection{Generation and the exceptional ratio}\label{sub:triend}

\begin{proof}[Proof of Theorem~\ref{th:triangle}]
Apply Theorems~\ref{th:twod}, \ref{th:geomzero}
and~\ref{th:geompoint}. With a zero middle letter
the positive endpoints are in different weight
classes. With two zero letters there is no positive
pair. If just $r$ has weight zero, we need $n$ odd
for the remaining letters to be conjugate and $m=2n$
for~\eqref{eq:obstruction}. The strict inequality
$1/m+1/n<1/2$ then gives $n\ge5$. In particular
the exception in~\eqref{eq:geomisolated} cannot
occur. Thus exactly the weights in~\eqref{eq:exception} fail
the one-sided test. The intrinsic join of
Section~\ref{sub:restrictarr} is independent of the
choice of a complete arrangement satisfying A{\rm(a)},
so no subdivision removes that failure. The filtration
statement for the essential arrangement in the other
diagrams follows from \cite[Corollary~6.4]{SeriesIV}.
\end{proof}

\begin{example}\label{ex:510}
For $(m,n)=(10,5)$ the positive system at $X(r)=0$
is the triangle with all exponents five. The word
$[s,r]_9$ has value $5L(s)-4L(r)$ for
$0<L(r)<L(s)$, whereas $(sr)^4w_{\{s,t\}}$ has value
$5L(s)$. On the axis their common value is five times
the remaining simple weight. The first word is a prefix of the second, so they are in
one right cell on the axis by Corollary~\ref{cor:gramzero}.
In the proof of Theorem~\ref{th:geomaxis} this is the
incident pair with $m_{st}=5$. The missing intersection
of the transported zero wall with the last terminal wall
excludes a path even after right translations by $r$.
\end{example}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:mainVI}]
Theorem~\ref{th:twod} gives the degree and filtration
assertions. Corollary~\ref{cor:gramzero} identifies the
right cells and their shortest members even at zero
weights. Corollary~\ref{cor:pairlevels} gives the order
at unit weights in the irreducible case and settles the
polygon conjecture. Theorem~\ref{th:geomzero} gives two-sided
generation and Theorem~\ref{th:geompoint} gives the stated
criterion. Changing signs on parameter classes preserves
each of the cell partitions by Section~\ref{sub:weight}.
\end{proof}

\end{document}